\documentclass[11pt,a4paper,reqno]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Characteristic rigidity, affine blindness, and two-error wire-cost bounds for generalized cube codes},
  pdfauthor={Ruifeng Cao},
  pdfkeywords={arithmetic tensor geometry, generalized cube codes, abelian group codes, stabilizer states, modular spectral functionals, fusion two-categories}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Inv}{Inv}
\DeclareMathOperator{\Ann}{Ann}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\bfb}{\mathbf{b}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\sx}{\mathsf{x}}
\newcommand{\sy}{\mathsf{y}}
\newcommand{\sz}{\mathsf{z}}

\title{Characteristic rigidity, affine blindness, and two-error\\wire-cost bounds for generalized cube codes}
\author{Ruifeng Cao\\[4pt]
\small School of Engineering, The University of Manchester,\\
\small Manchester M13 9PL, United Kingdom\\[2pt]
\small \href{mailto:ruifeng.cao@manchester.ac.uk}{\texttt{ruifeng.cao@manchester.ac.uk}}
\quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\texttt{0000-0001-9077-9561}}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
Two recent developments link finite abelian codes to multilinear geometry: the Gaussian cut formula of arithmetic tensor geometry evaluates Euclidean spectral functionals on abelian subgroup code tensors, and generalized cube codes exhibit characteristic-dependent entanglement entropies on one bipartite cut. This paper proves an exact weighted self-dual dictionary whenever the cube parameter minus one is invertible in the coefficient ring. Under that condition, the bipartite logarithmic flattening rank of a generalized cube code tensor equals the von Neumann entropy of its pure Calderbank--Shor--Steane (CSS) stabilizer state. Under every affine map into any Euclidean space, strictly positive Radon convex-combination identities force both halves of the characteristic-sensitive cut to share a diagonal segment. Every Euclidean-flat spectral functional is therefore blind to the characteristic transition. On the canonical unit three-cube, greedy projection-order bases remain unimodular across all 96 Weyl subchambers, yielding a universal value of six times the binary logarithm of the modulus. Separating the two halves breaks affine blindness via an exact Gaussian margin law. On planar parity rectangles, characteristic-two codes route along the perimeter, whereas odd primes and cyclic rings of even composite order replace vertical sides by crossed diagonals. On the three-by-four rectangle, this produces a two-bit excess for the four-element cyclic ring over the four-element field. In four dimensions, the minimal isometric parity lift shows a quartic onset and a Steiner mean-width expansion. Modular spectral evaluation yields asymptotic even-radix two-error wire-cost bounds, and a Forney--Trott coset-block decomposition extends the single-copy two-error rank bound to arbitrary abelian codes. Finally, for surface-defect junction codes of binary-cube fusion two-categories, the cyclic-four separation induces a two-bit extension jump on the three-by-four rectangle.
\end{abstract}



\section{Introduction}\label{sec:intro}

Arithmetic tensor geometry connects the asymptotic complexity of algebraic tensors over number fields to convex geometry in auxiliary Euclidean spaces \cite{OpenAI2026ATG}. Combining asymptotic spectrum theory \cite{Strassen1988,WigdersonZuiddam2026} with convex-hull diversity weights \cite{BryantTupper2014}, ordinary spectral functionals in \cite{OpenAI2026ATG} evaluate a shared index to the normalized Gaussian mean width of the convex hull of its support, multiplied by the binary logarithm of its alphabet size. In the plane, this width reduces to half the perimeter of the convex hull. A structural theorem in \cite{OpenAI2026ATG} constructs modular spectral functionals on every Euclidean flat that remain monotone under an asymptotic comparison admitting both small Euclidean norm errors and large integral errors divisible by high powers of two. The Gaussian cut formula of \cite[Appendix~A]{OpenAI2026ATG} evaluates all ordinary Euclidean-flat spectral functionals on any finite abelian subgroup code tensor as a Gaussian average of integrated logarithmic cut ranks. This generalizes trellis state-space descriptions of group codes \cite{ForneyTrott1993,ForneyTrott2004} and connects directly to bipartite entanglement entropies of bilocal group-algebra and Calderbank--Shor--Steane (CSS) states \cite{HammaIonicioiuZanardi2005,SongCao2026}.

Independently, Song and Cao \cite{SongCao2026} established arithmetic rigidity across local Hilbert-space dimensions through erasure correction on the Fano plane and stabilizer-state entropy cones. A family of generalized cube codes encodes affine functions on a sparse subset of vertices of a binary hypercube and is weighted self-dual whenever the cube parameter minus one is invertible in the coefficient ring. For any prime characteristic and any strictly larger prime, the normalized entanglement entropies of the associated CSS states agree on every subset of parties except one bipartition separating the two halves of the vertex set. On that cut, the normalized entropy for the larger prime exceeds that for the smaller prime by two. For the minimal three-dimensional cube, this yields an eight-party witness separating qubits from odd-prime qudits and separating the cyclic four-level ring from the four-element Galois field.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_cube_rigidity.pdf}
\caption{Geometric mechanism of affine blindness and separation for generalized cube codes. (a)~Canonical unit three-cube in $\R^3$: the even-weight tetrahedron $S_{\mathrm{even}}^{(2)}$ (teal circles) and odd-weight tetrahedron $S_{\mathrm{odd}}^{(2)}$ (vermilion triangles) share the barycenter $(\frac{1}{2},\frac{1}{2},\frac{1}{2})$ (black cross), preventing proper hyperplane separation. (b)~Normalized planar bipartite-column routing excess $\Delta H_p(x)/\ell = 2(\sqrt{(\eta/\ell)^2+1}-1)$ per unit vertical length for horizontal separation $\eta$ and vertical side $\ell$. At $p=2$, this is realized by $x_{\mathrm{rect}}(\eta,\ell)$, where $\Delta H_2(x_{\mathrm{rect}})$ also equals the raw $\Z/4\Z$ minus $\F_4$ bit gap; markers show the three Pythagorean aspect ratios $(5,12)$, $(3,4)$, and $(12,5)$. (c)~Minimal four-dimensional parity-lift normalized gap $\Delta H_2(x_\eta)$ for lift amplitude $\eta$ on a log--log scale, matching the quartic onset $\eta^4/\pi$ (dashed) and the Steiner expansion $2\eta - 2W(T_{\mathrm{reg}}) + (3 + 4\sqrt{3}/\pi)\eta^{-1}$ (dash-dotted), where $W(T_{\mathrm{reg}})$ is the normalized Gaussian mean width of an inscribed regular tetrahedron of edge length $\sqrt{2}$.}
\label{fig:overview}
\end{figure}

Combining these two lines raises a geometric question: does the Euclidean spectral functional of a generalized cube code detect its characteristic transition on the ambient hypercube? Figure~\ref{fig:overview} summarizes the answer. First, strictly positive Radon convex-combination identities place a common diagonal segment inside the convex hulls of both halves for every prime. Every affine projection into any Euclidean dimension leaves the characteristic-sensitive cut inseparable; every Euclidean-flat spectral functional is therefore blind to the characteristic jump. Second, non-affine planar bipartite columns or orthogonal parity lifts open a positive-measure cone of separating hyperplanes. Their Gaussian integrals yield closed-form routing dichotomies and elementary asymptotic laws. Third, because code tensors have integer entries, modular spectral evaluation extends these separations to asymptotic even-radix two-error wire-cost bounds. In parallel, a Forney--Trott coset-block decomposition transfers the single-copy two-error flattening-rank bound of \cite[Theorem~2.1]{OpenAI2026ATG} to arbitrary abelian codes.

A fourth connection links binary-cube rigidity to recent classifications of group-theoretical fusion two-categories \cite{DecoppetYu2025CMP,LinWangZheng2026}. On the eight-element elementary abelian group underlying the three-cube, Lin, Wang, and Zheng \cite{LinWangZheng2026} identify 36 monoidal equivalence classes across nine fusion tables and seven Morita classes. Eleven of these classes admit neither a graded two-group model nor a two-representation model. Cases~4 and~5 (three rank-twelve classes with a gauged two-dimensional subgroup) share four invertible surface defects. However, a single quartic four-cocycle twists the invertible surface group from the Klein four-group to the cyclic group of order four. Placing the corresponding affine cube surface-defect junction codes on the planar parity rectangle separates the two extension classes by two bits at equal site dimension. Meanwhile, all eleven non-two-group classes exhibit strict index-two truncation of their invertible sector.

The remainder of this paper proceeds as follows. Section~\ref{sec:blindness} establishes notation, proves the weighted self-dual stabilizer--code dictionary, proves universal all-prime affine Radon blindness, and evaluates the canonical three-cube across all integer moduli. Section~\ref{sec:margins} derives the Gaussian separation-margin law, the planar parity-rectangle dichotomy, the minimal parity-lift dimension, and the four-dimensional asymptotic expansions. Section~\ref{sec:two-error} proves asymptotic even-radix two-error wire-cost bounds and the single-copy two-error flattening-rank bound for arbitrary abelian codes. Section~\ref{sec:fusion2cat} applies these bounds to the invertible surface-defect junction codes of the 36 binary-cube fusion two-category classes. Appendix~\ref{app:verification} documents the independent exact and quadrature verification checks.

\section{Self-dual dictionary and universal affine blindness}\label{sec:blindness}

\subsection{Notation, abelian code tensors, and modular spectral functionals}\label{sec:prelim}

Throughout the paper, $\log_2$ denotes the binary logarithm, and all spectral functionals $H$ follow the base-$2$ convention of \cite{OpenAI2026ATG}. Table~\ref{tab:notation} lists primary meanings and first formal definitions of recurring symbols.

\begin{table}[!htbp]
\centering
\caption{Summary of principal notation, primary meanings, and first formal definitions (previewed geometrically in Figure~\ref{fig:overview}).}
\label{tab:notation}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{9.1cm}>{\raggedright\arraybackslash}p{1.6cm}@{}}
\toprule
Symbol & Primary meaning & First def. \\
\midrule
$p,\, q$ & Prime integers with $p < q$ & Sec.~\ref{sec:cube-dict} \\
$t,\, M = t+1$ & Cube parameter ($t \ge 2$) and ambient dimension & Sec.~\ref{sec:cube-dict} \\
$N,\, R,\, \F,\, \F_{p^k},\, k$ & Modulus ($N \ge 2$), ring, field, Galois field, degree & Sec.~\ref{sec:prelim} \\
$d,\, n,\, D,\, \preceq_D,\, \preceq_{\mathrm{M}}$ & Dimension, power, even radix, modular preorders & Sec.~\ref{sec:prelim} \\
$J,\, \{A_j\}_{j\in J},\, S,\, \pi_S$ & Index set, alphabets, cut subset, projection & Sec.~\ref{sec:prelim} \\
$C,\, C',\, T_C,\, r_{T_C}(S)$ & Abelian codes, code tensor, flattening rank & Sec.~\ref{sec:prelim} \\
$x,\, P,\, g,\, \tau$ & Placement, image set, Gaussian vector, threshold & Sec.~\ref{sec:prelim} \\
$H,\, H_C,\, H_{\mathrm{mod}},\, \cD_P(\alpha)$ & Spectral functionals (bits), shared-index tensor & Sec.~\ref{sec:prelim} \\
$W(P)$ & Normalized Gaussian mean width of $\conv(P)$ & Sec.~\ref{sec:prelim} \\
$\widetilde{X}_n,\, G_n,\, L_n,\, \varepsilon_{\mathrm{copy}},\, c_{\mathrm{acc}}$ & Approximant, errors, copy and precision rates & Sec.~\ref{sec:prelim} \\
$E_t,\, S_{\mathrm{even}}^{(t)},\, S_{\mathrm{odd}}^{(t)}$ & Vertex set ($|E_t|=2t+4$) and parity halves & Sec.~\ref{sec:cube-dict} \\
$e_1,\dots,e_M,\, c_{\mathbf{1}},\, w_v$ & Standard basis of $\R^M$, all-ones row, weights & Sec.~\ref{sec:cube-dict} \\
$\cG_t,\, C_t(R),\, \cS_C(X)$ & Affine matrix, cube code, CSS entropy (bits) & Sec.~\ref{sec:cube-dict} \\
$x_{\mathrm{can}},\, x_{\mathrm{cube}},\, \Psi$ & Canonical inclusion, three-cube map, affine map & Sec.~\ref{sec:cube-dict} \\
$\Delta H_p(x),\, \eta,\, \ell,\, \xi_+$ & Normalized gap, separation, side, positive part & Sec.~\ref{sec:planar} \\
$x_{\mathrm{rect}},\, \cQ_{ab},\, \ind_{2\mid N}$ & Planar rectangle, corner clusters, parity indicator & Sec.~\ref{sec:planar} \\
$\chi_{\mathrm{odd}},\, x_\eta,\, d_\eta,\, T_{\mathrm{reg}}$ & Odd indicator, lift map, metric, regular tetrahedron & Sec.~\ref{sec:lift} \\
$\Delta_{p+1}(g),\, \phi,\, \bar{\Phi}$ & Overlap, standard normal density and upper tail & Sec.~\ref{sec:lift} \\
$a_{\mathrm{pow}},\, b_{\mathrm{pow}},\, K_{\mathrm{sum}},\, \cW_i$ & Tensor powers, sum count, wire/index product & Sec.~\ref{sec:two-error} \\
$F_S,\, Z,\, G,\, \cE,\, b,\, Q,\, \varepsilon$ & Flattening, approximant, errors, bits, rel.\ norm & Sec.~\ref{sec:two-error} \\
$u_{\mathrm{blk}},\, v_{\mathrm{blk}},\, n_{\mathrm{err}}$ & Coset-block sizes and nonzero error-entry count & Sec.~\ref{sec:two-error} \\
$\Z_m,\, V,\, U_{\mathrm{sub}},\, Q_{\mathrm{quot}},\, K$ & Cyclic group, $\Z_2^3$, subgroup, quotient, stabilizer & Sec.~\ref{sec:fusion2cat} \\
$\cC,\, \cP_{k_{\mathrm{Q}}},\, \sx,\sy,\sz$ & Fusion two-category, quartic cocycle, variables & Sec.~\ref{sec:fusion2cat} \\
$d_U,\, k_{\mathrm{Q}},\, m_{\mathrm{lin}},\, p_{\mathrm{ext}}$ & $\dim U_{\mathrm{sub}}$, quartic index, lines, $\sx^2\sy\sz$ bit & Sec.~\ref{sec:fusion2cat} \\
$\Inv(\cC),\, \Gamma,\, H_{\mathrm{rect}}$ & Invertibles, degree image, $3\times 4$ rectangle cost & Sec.~\ref{sec:fusion2cat} \\
\bottomrule
\end{tabular}
\end{table}

Let $J$ be a finite nonempty index set with $|J| \ge 2$, let $\{A_j\}_{j\in J}$ be finite abelian groups, and let $C \subseteq \prod_{j\in J} A_j$ be a subgroup (or an affine coset of a subgroup). With $\{\bfb_a : a \in A_j\}$ denoting the standard basis of the local vector space over a field $\F$, the associated \emph{abelian code tensor} is
\begin{equation}\label{eq:code-tensor}
T_C = \sum_{\mathbf{u} \in C} \bigotimes_{j \in J} \bfb_{u_j},
\end{equation}
where $\mathbf{u} = (u_j)_{j\in J}$ runs over all codewords of $C$. Every entry of $T_C$ in standard bases lies in $\{0,1\}$, so $T_C$ is defined integrally over $\Q$, over every finite field, and over $\C$. For any subset $S \subseteq J$ with complement $S^c = J \setminus S$, let $\pi_S : C \to \prod_{j\in S} A_j$ denote coordinate projection, and let $r_{T_C}(S)$ denote the matrix rank of the flattening of $T_C$ across $S \mid S^c$ (equal to~$1$ on trivial cuts).

Consider a placement $x : J \to \R^d$ assigning each tensor factor to a point $x(j) \in \R^d$. An ordinary spectral functional $H$ on the Euclidean flat $\R^d$ over $\F$ groups factors sharing a point and is monotone under local tensor restrictions. It is also multiplicative under tensor products (additive after taking $\log_2$) and additive on block-disjoint direct sums supported at a single point. On an $\alpha$-level shared-index tensor $\cD_P(\alpha)$ (for an integer $\alpha \ge 1$) supported on a nonempty finite set $P \subset \R^d$, such a functional evaluates to \cite[Theorem~4.2]{OpenAI2026ATG}
\begin{equation}\label{eq:mean-width}
H\bigl(\cD_P(\alpha)\bigr) = W(P)\log_2 \alpha,
\qquad
W(P) = \sqrt{2\pi}\,\E_{g \sim \cN(0, I_d)}\!\left[\max_{y \in P} g \cdot y\right],
\end{equation}
where $g \sim \cN(0,I_d)$ is a standard Gaussian vector in $\R^d$ and $W(P)$ is the normalized Gaussian mean width of $\conv(P)$. (In \cite{OpenAI2026ATG}, $W(P)$ is written $\delta(P)$ or $\Delta(P)$; this paper reserves $\Delta$ strictly for spectral gaps and overlap margins.) When $W(P) > 0$, the quantity $2^{H/W(P)}$ is additive on block-disjoint direct sums over $P$. Geometrically, $W$ equals segment length $\ell_{\mathrm{seg}}$ on a line segment, half the perimeter on a convex polygon in $\R^2$, and $3$ on the unit cube $[0,1]^3 \subset \R^3$.

The Gaussian cut formula \cite[Theorem~A.1]{OpenAI2026ATG} evaluates every ordinary Euclidean-flat spectral functional on $T_C$ independently of both $\F$ and the choice of functional:
\begin{equation}\label{eq:gaussian-cut}
H_C(x) = H(T_C; x)
= \frac{\sqrt{2\pi}}{2}\,\E_{g \sim \cN(0,I_d)}\!
\int_{-\infty}^{\infty} \log_2 r_{T_C}\!\bigl(\{j \in J : g \cdot x(j) > \tau\}\bigr)\,\dd\tau,
\end{equation}
where $\tau \in \R$ is the linear threshold and the flattening rank satisfies the Forney--Trott coset formula \cite[Eq.~(A.7)]{OpenAI2026ATG},
\begin{equation}\label{eq:forney-trott}
r_{T_C}(S) = \frac{|\pi_S C|\,|\pi_{S^c} C|}{|C|}.
\end{equation}
Equation~\eqref{eq:forney-trott} holds over every field $\F$ because the nonzero part of the flattening of $T_C$ permutes into disjoint all-ones blocks of equal size, as recalled in Section~\ref{sec:two-error}. Moreover, $\log_2 r_{T_C}(S)$ vanishes whenever $\{j : g\cdot x(j) > \tau\}$ is empty or all of $J$, so the integral in Eq.~\eqref{eq:gaussian-cut} is supported on $[\min_j g\cdot x(j),\, \max_j g\cdot x(j)]$. In words, the spectral value of a code tensor averages the total logarithmic cut rank encountered as a random hyperplane sweeps across its placement.

For rational tensors $X, Y$ on the same finite set $J$ of at least two points, fix an even integer radix $D \ge 2$. Following \cite[Definition~5.1 and Lemma~5.4]{OpenAI2026ATG}, write $X \preceq_D Y$ (for integral representatives) if for every $\varepsilon_{\mathrm{copy}} > 0$ and every integer precision rate $c_{\mathrm{acc}} \ge 1$, all sufficiently large $n$ admit a decomposition
\begin{equation}\label{eq:modular-preorder}
X^{\otimes n} = \widetilde{X}_n + G_n + L_n,
\qquad
(G_n)_i \in D^{c_{\mathrm{acc}} n}\Z,
\qquad
|(L_n)_i| \le D^{-c_{\mathrm{acc}} n},
\end{equation}
where $G_n$ is a divisible high error and $L_n$ is a small norm error at every entry $i$. Here $\widetilde{X}_n$ is a tensor restriction of at most $2^{\varepsilon_{\mathrm{copy}} n}$ direct copies of $Y^{\otimes n}$, using local maps with entries in $\Z[1/D]$ whose absolute values and denominators are both bounded by $D^{\cO_{X,Y,c_{\mathrm{acc}},\varepsilon_{\mathrm{copy}}}(n)}$. Roughly speaking, this preorder declares one tensor reducible to another whenever large tensor powers agree up to both tiny floating-point noise and huge high-order carry errors. The dyadic preorder $\preceq_{\mathrm{M}}$ is the case $D=2$, and \cite[Lemma~5.4]{OpenAI2026ATG} shows that $X \preceq_D Y$ implies $X \preceq_{\mathrm{M}} Y$ for every even $D \ge 2$. By \cite[Theorem~5.8 and Corollary~5.9]{OpenAI2026ATG}, there exists a compatible isometry-invariant family of modular spectral functionals $H_{\mathrm{mod}}$ on all finite placements of rational tensors in any Euclidean space $\R^d$. Each $H_{\mathrm{mod}}$ satisfies $H_{\mathrm{mod}}(X; x) \le H_{\mathrm{mod}}(Y; x)$ whenever $X \preceq_{\mathrm{M}} Y$ (hence whenever $X \preceq_D Y$) and agrees with $W(P)\log_2 \alpha$ on shared indices.

\subsection{Generalized cube codes and affine blindness}\label{sec:cube-dict}

Fix an integer $t \ge 2$ and set $M = t + 1$. Let $e_1,\dots,e_M$ be the standard basis vectors of $\R^M$ (distinct from the local tensor bases $\bfb_a$) and set the row vector $c_{\mathbf{1}} = (1,\dots,1) \in \{0,1\}^M$. Following \cite[Definition~1 and Supplementary Note~8.2]{SongCao2026}, define the $(2M+2)$-element vertex set
\begin{equation}\label{eq:Et-def}
E_t = \{0,\, e_1,\dots,e_M,\, c_{\mathbf{1}}-e_1,\dots,c_{\mathbf{1}}-e_M,\, c_{\mathbf{1}}\} \subset \{0,1\}^M,
\end{equation}
which partitions into the two $(M+1)$-element subsets
\begin{equation}\label{eq:parity-halves}
S_{\mathrm{even}}^{(t)} = \{0,\, c_{\mathbf{1}}-e_1,\dots,c_{\mathbf{1}}-e_M\},
\qquad
S_{\mathrm{odd}}^{(t)} = \{e_1,\dots,e_M,\, c_{\mathbf{1}}\}.
\end{equation}
For $t = 2$ ($M = 3$), $E_2 = \{0,1\}^3$ is the entire unit three-cube, and $S_{\mathrm{even}}^{(2)}, S_{\mathrm{odd}}^{(2)}$ are its even- and odd-weight Hamming-parity tetrahedra. For general $t \ge 2$, the two sets correspond to the positive- and negative-sign classes of the duality weight vector $w$ below. Let $\cG_t$ be the $(M+1)\times(2M+2)$ integer matrix whose column indexed by $v = (v_1,\dots,v_M) \in E_t$ is $(1, v_1,\dots,v_M)^{\mathsf{T}}$. For any nontrivial finite commutative ring $R$ ($|R| \ge 2$, specifically $R = \Z/N\Z$ with $N \ge 2$ or $R = \F_{p^k}$), the \emph{generalized cube code} $C_t(R) \le R^{E_t}$ is the row space of $\cG_t$ over $R$. It consists of all restrictions of affine functions $v \mapsto a_0 + \sum_{j=1}^M a_j v_j$ to $E_t$. Because the columns at $0, e_1,\dots,e_M$ form a unimodular $(M+1)\times(M+1)$ matrix, $C_t(R)$ is a free $R$-module direct summand of rank $M+1$, with $|C_t(R)| = |R|^{M+1} = |R|^{(2M+2)/2}$. For any subset $X \subseteq E_t$ and any $R$-submodule $K' \subseteq R^X$, write $(K')^\perp = \{y \in R^X : \sum_{v\in X} y_v u_v = 0 \text{ for all } u \in K'\}$ for its dot-product orthogonal complement.

Assign the integer weight vector $w = (w_v)_{v\in E_t}$ by
\begin{equation}\label{eq:weights}
w_0 = t - 1, \qquad w_{e_j} = -1, \qquad w_{c_{\mathbf{1}}-e_j} = +1, \qquad w_{c_{\mathbf{1}}} = -(t - 1)
\quad (1 \le j \le M).
\end{equation}
The weights alternate in sign between $S_{\mathrm{even}}^{(t)}$ (positive) and $S_{\mathrm{odd}}^{(t)}$ (negative), with endpoints weighted by $\pm(t-1)$ so that all zero-, first-, and second-order moments vanish identically. For any subgroup code $C \le (\Z/N\Z)^J$ (or inside $R^J$ for a finite abelian group $(R,+)$), the pure CSS state $|C\rangle = |C|^{-1/2}\sum_{\mathbf{u}\in C} |\mathbf{u}\rangle$ has bipartite von Neumann entropy in bits given by \cite[Supplementary Lemma~1.5]{SongCao2026}:
\begin{equation}\label{eq:css-entropy}
\cS_C(X) = \log_2 |\pi_X C| + \log_2 |\pi_{X^c} C| - \log_2 |C|
\qquad (X \subseteq J),
\end{equation}
which matches $\log_2 r_{T_C}(X)$ from Eq.~\eqref{eq:forney-trott} term by term (cf.\ \cite[Appendix~A]{OpenAI2026ATG}).

\begin{theorem}[Self-dual dictionary, affine Radon blindness, and canonical three-cube value]\label{thm:blindness}
Let $t \ge 2$, $M = t+1$, and $E_t = S_{\mathrm{even}}^{(t)} \sqcup S_{\mathrm{odd}}^{(t)}$ be as in Eqs.~\eqref{eq:Et-def}--\eqref{eq:parity-halves}, and let $x_{\mathrm{can}} : E_t \hookrightarrow \R^M$ be the canonical inclusion.
\begin{enumerate}
\item[\textup{(1)}] \textbf{Weighted self-dual spectral dictionary.} For every nontrivial finite commutative ring $R$ ($|R| \ge 2$) in which $t - 1$ is a unit (in particular, $R = \Z/N\Z$ whenever $\gcd(t-1,N)=1$, and every $N \ge 2$ when $t=2$), the generalized cube code satisfies $C_t(R)\diag(w) = C_t(R)^\perp$. Consequently, for every subset $X \subseteq E_t$,
\begin{equation}\label{eq:self-dual-dict}
\log_2 r_{T_{C_t(R)}}(X) = \cS_{C_t(R)}(X) = 2\log_2 |\pi_X C_t(R)| - |X|\log_2 |R|.
\end{equation}
\item[\textup{(2)}] \textbf{Universal affine Radon blindness.} For every prime $p \ge 2$, every prime $q > p$, every Euclidean dimension $d \ge 1$, and every affine map $\Psi : \R^{p+1} \to \R^d$, the convex hulls $\conv(\Psi(S_{\mathrm{even}}^{(p)}))$ and $\conv(\Psi(S_{\mathrm{odd}}^{(p)}))$ share the image of the diagonal segment $[\frac{1}{p+1}c_{\mathbf{1}},\, \frac{p}{p+1}c_{\mathbf{1}}]$, and their relative interiors intersect at $\Psi(\frac{1}{2}c_{\mathbf{1}})$. No hyperplane in $\R^d$ properly (or strictly) separates $\Psi(S_{\mathrm{even}}^{(p)})$ from $\Psi(S_{\mathrm{odd}}^{(p)})$, and every Euclidean-flat spectral functional satisfies
\begin{equation}\label{eq:affine-blindness}
\frac{H\bigl(T_{C_p(\F_p)};\, \Psi \circ x_{\mathrm{can}}\bigr)}{\log_2 p}
= \frac{H\bigl(T_{C_p(\F_q)};\, \Psi \circ x_{\mathrm{can}}\bigr)}{\log_2 q}.
\end{equation}
\item[\textup{(3)}] \textbf{Canonical three-cube value across all moduli.} For $t = 2$, every integer modulus $N \ge 2$, and every Galois field $\F_{p^k}$, the canonical unit three-cube placement $x_{\mathrm{cube}} = x_{\mathrm{can}} : \{0,1\}^3 \hookrightarrow \R^3$ gives
\begin{equation}\label{eq:cube-6logN}
H\bigl(T_{C_2(\Z/N\Z)};\, x_{\mathrm{cube}}\bigr) = 6\log_2 N = 2\,W(\{0,1\}^3)\log_2 N,
\end{equation}
and identically $H(T_{C_2(\F_{p^k})}; x_{\mathrm{cube}}) = 6k\log_2 p$.
\end{enumerate}
\end{theorem}

These three statements yield one geometric picture. Although the generalized cube code tensor reproduces the full weighted self-dual stabilizer entropy vector, neither the canonical $(p+1)$-cube nor any of its affine projections separates characteristic~$p$ from characteristic~$q$. On the canonical unit three-cube ($t = 2$), every Euclidean-flat spectral functional evaluates across all integer moduli and finite fields to twice the cube mean width per base-$2$ digit. The proof joins the weighted Gram identity of \cite[Lemma~2]{SongCao2026}, the one-cut theorem \cite[Supplementary Proposition~8.2]{SongCao2026}, a strictly positive Radon witness, and the projection-order formula \cite[Proposition~A.5]{OpenAI2026ATG}.

\begin{proof}
For~(1), evaluate $\cG_t\diag(w)\cG_t^{\mathsf{T}}$ over $\Z$ using $M = t+1$ and $v_j^2 = v_j$ for $v \in E_t \subset \{0,1\}^M$:
\begin{subequations}\label{eq:gram-all}
\begin{align}
\sum_{v\in E_t} w_v &= (t-1) - M + M - (t-1) = 0, \label{eq:gram-1} \\
\sum_{v\in E_t} w_v v_j &= -1 + (M-1) - (t-1) = 0, \label{eq:gram-2} \\
\sum_{v\in E_t} w_v v_j v_{j'} &= (M-2) - (t-1) = 0 \qquad (j \neq j'), \label{eq:gram-3}
\end{align}
\end{subequations}
while $\sum_v w_v v_j^2 = \sum_v w_v v_j = 0$. Thus $C_t(R)\diag(w) \subseteq C_t(R)^\perp$ over any commutative ring $R$ (cf.\ \cite[Supplementary Note~8.2, Proof of Lemma~2]{SongCao2026}). Because the columns at $0, e_1,\dots,e_M$ form a unimodular $(M+1)\times(M+1)$ block, $C_t(R)$ is a free direct summand of $R^{E_t}$, so $R^{E_t}/C_t(R) \cong R^{M+1}$ and $|C_t(R)^\perp| = |R|^{M+1} = |C_t(R)|$. When $t - 1 \in R^\times$, every entry of $w$ is a unit in $R$, giving $|C_t(R)\diag(w)| = |C_t(R)| = |C_t(R)^\perp|$ and therefore $C_t(R)\diag(w) = C_t(R)^\perp$. Moreover, integer Smith normal form of the column submatrix $\cG_{t,X}$ yields $U_{\mathrm{S}}\cG_{t,X}V_{\mathrm{S}} = \diag(\sigma_1,\dots,\sigma_{\rho_{\mathrm{S}}},0,\dots,0)$ with $U_{\mathrm{S}} \in \GL_{M+1}(\Z)$, $V_{\mathrm{S}} \in \GL_{|X|}(\Z)$, and nonzero integers $\sigma_i$. Reducing $V_{\mathrm{S}}$ to $R$ gives $\pi_X C_t(R) \cong \bigoplus_{i=1}^{\rho_{\mathrm{S}}} \sigma_i R$ and identifies $(\pi_X C_t(R))^\perp$ via $V_{\mathrm{S}}^{\mathsf{T}}$ with $\bigl(\bigoplus_{i=1}^{\rho_{\mathrm{S}}} \Ann_R(\sigma_i R)\bigr) \oplus R^{|X|-\rho_{\mathrm{S}}}$. The exact sequence $0 \to \Ann_R(\sigma_i R) \to R \to \sigma_i R \to 0$ therefore ensures that $|(\pi_X C_t(R))^\perp| = |R|^{|X|}/|\pi_X C_t(R)|$ even when $R$ is non-Frobenius. Since $\ker(\pi_{X^c}|_{C_t(R)^\perp}) = C_t(R)^\perp \cap R^X = (\pi_X C_t(R))^\perp$ and unit scaling preserves projection orders,
\begin{equation}\label{eq:dual-proj}
|\pi_{X^c} C_t(R)| = \frac{|C_t(R)^\perp|\,|\pi_X C_t(R)|}{|R|^{|X|}}
= \frac{|R|^{|X^c|}\,|\pi_X C_t(R)|}{|C_t(R)|}.
\end{equation}
Substituting Eq.~\eqref{eq:dual-proj} into Eqs.~\eqref{eq:forney-trott} and~\eqref{eq:css-entropy} and using $|C_t(R)|^2 = |R|^{2M+2} = |R|^{|X|+|X^c|}$ yields Eq.~\eqref{eq:self-dual-dict}.

For~(2), let $p \ge 2$ be prime and $M = p+1$. Consider the strictly positive midpoint Radon identity
\begin{equation}\label{eq:radon-id}
\frac{p-1}{2p}\,c_{\mathbf{1}} + \sum_{j=1}^{p+1}\frac{1}{2p}\,e_j
= \frac{1}{2}\,c_{\mathbf{1}}
= \frac{p-1}{2p}\,0 + \sum_{j=1}^{p+1}\frac{1}{2p}\,(c_{\mathbf{1}} - e_j).
\end{equation}
All coefficients in Eq.~\eqref{eq:radon-id} are strictly positive (since $p-1 \ge 1$) and sum on each side to $(p-1 + p+1)/(2p) = 1$, while the vectors sum to $((p-1)+1)c_{\mathbf{1}}/(2p) = \frac{1}{2}c_{\mathbf{1}}$ and $((p+1)-1)c_{\mathbf{1}}/(2p) = \frac{1}{2}c_{\mathbf{1}}$, respectively. More generally, $\frac{1}{p+1}\sum_{j=1}^{p+1} e_j = \frac{1}{p+1}c_{\mathbf{1}} \in \conv(S_{\mathrm{odd}}^{(p)})$ and $c_{\mathbf{1}} \in S_{\mathrm{odd}}^{(p)}$, so $[\frac{1}{p+1}c_{\mathbf{1}}, c_{\mathbf{1}}] \subseteq \conv(S_{\mathrm{odd}}^{(p)})$; symmetrically, $[0, \frac{p}{p+1}c_{\mathbf{1}}] \subseteq \conv(S_{\mathrm{even}}^{(p)})$. Thus the intersection contains $[\frac{1}{p+1}c_{\mathbf{1}}, \frac{p}{p+1}c_{\mathbf{1}}]$. Because any affine map $\Psi : \R^{p+1} \to \R^d$ preserves convex combinations, $\Psi(\frac{1}{2}c_{\mathbf{1}})$ lies in the relative interiors of both $\conv(\Psi(S_{\mathrm{even}}^{(p)}))$ and $\conv(\Psi(S_{\mathrm{odd}}^{(p)}))$. Hence no hyperplane in $\R^d$ properly or strictly separates the two sets, and for every $g \in \R^d$ and $\tau \in \R$, the strict half-space $U_{g,\tau} = \{v \in E_p : g\cdot\Psi(v) > \tau\}$ can never equal $S_{\mathrm{even}}^{(p)}$ or $S_{\mathrm{odd}}^{(p)}$. (If $\Psi(E_p)$ lies inside a proper affine subspace of $\R^d$, a containing hyperplane separates the two sets only improperly and still leaves every strict half-space $U_{g,\tau}$ unchanged.) By \cite[Supplementary Proposition~8.2]{SongCao2026} (and Eq.~\eqref{eq:self-dual-dict}), for every prime $q > p$ the normalized cut log-ranks $\log_2 r_{T_{C_p(\F_p)}}(X)/\log_2 p$ and $\log_2 r_{T_{C_p(\F_q)}}(X)/\log_2 q$ agree on every subset $X \subseteq E_p$ except $S_{\mathrm{even}}^{(p)}$ and $S_{\mathrm{odd}}^{(p)}$ (taking values $p$ and $p+2$ there). The integrands in Eq.~\eqref{eq:gaussian-cut} therefore coincide identically for all $(g,\tau)$, proving Eq.~\eqref{eq:affine-blindness}.

For~(3), let $C = C_2(R)$ and apply the projection-order formula \cite[Proposition~A.5]{OpenAI2026ATG} to $x_{\mathrm{cube}} : \{0,1\}^3 \hookrightarrow \R^3$:
\begin{equation}\label{eq:proj-order-cube}
H\bigl(T_C;\, x_{\mathrm{cube}}\bigr)
= \sqrt{2\pi}\,\E_{g \sim \cN(0,I_3)}\!\left[\sum_{j=1}^{8} \kappa_j(g)\,g \cdot \bigl(u^{(j)} - \tfrac{1}{2}c_{\mathbf{1}}\bigr)\right],
\end{equation}
where $u^{(1)},\dots,u^{(8)}$ orders $\{0,1\}^3$ by decreasing $g\cdot u^{(j)}$, $\kappa_j(g) = \log_2(|\pi_{\Pi_j} C|/|\pi_{\Pi_{j-1}} C|)$ for prefix $\Pi_j = \{u^{(1)},\dots,u^{(j)}\}$ ($\Pi_0 = \varnothing$), and subtracting $\frac{1}{2}c_{\mathbf{1}}$ uses translation invariance. The signed-permutation Weyl group $B_3$ (order $48$) preserves $\{0,1\}^3$, the center $\frac{1}{2}c_{\mathbf{1}}$, the code $C_2(R)$, and the Gaussian law $\cN(0,I_3)$. It suffices to evaluate the sum inside the fundamental chamber $g_1 > g_2 > g_3 > 0$, which the hyperplane $g_1 = g_2 + g_3$ splits into two subchambers (yielding $48 \times 2 = 96$ open cones in total):
\begin{equation}\label{eq:b3-orders}
\begin{aligned}
\text{Subchamber A }(g_1 > g_2+g_3): &\quad 111,\,110,\,101,\,100,\,011,\,010,\,001,\,000, \\
\text{Subchamber B }(g_1 < g_2+g_3): &\quad 111,\,110,\,101,\,011,\,100,\,010,\,001,\,000.
\end{aligned}
\end{equation}
In Subchamber~B, the first four vertices $\cB = \{111,110,101,011\}$ have column submatrix
\begin{equation}\label{eq:unimod-basis}
\cG_{2,\cB} =
\begin{pmatrix}
1 & 1 & 1 & 1 \\
1 & 1 & 1 & 0 \\
1 & 1 & 0 & 1 \\
1 & 0 & 1 & 1
\end{pmatrix},
\qquad
\det \cG_{2,\cB} = 1.
\end{equation}
In Subchamber~A, the fourth vertex $100$ equals the integer affine combination $110 + 101 - 111$, so it lies in the column span of $\{111,110,101\}$ over every ring $R$ (contributing $\kappa_4(g) = 0$), and the fifth vertex $011$ completes the same unimodular basis $\cB$ of Eq.~\eqref{eq:unimod-basis}. Because $\cG_{2,\cB} \in \GL_4(\Z)$, its inverse identifies the projection $\pi_{\cB} : C_2(R) \to R^{\cB}$ as an $R$-module isomorphism, so $|\pi_U C_2(R)| = |R|^{|U|}$ for every subset $U \subseteq \cB$ and every prefix containing $\cB$ surjects onto $C_2(R)$. Thus $\kappa_j(g) = \log_2 |R|$ for $u^{(j)} \in \cB$ and $0$ otherwise, uniformly for every $R = \Z/N\Z$ ($N \ge 2$) and every $\F_{p^k}$. Summing the centered coordinates over $\cB$ yields $\sum_{v\in \cB} (v - \frac{1}{2}c_{\mathbf{1}}) = (3,3,3) - (2,2,2) = (1,1,1)$, so the inner sum equals $(g_1 + g_2 + g_3)\log_2 |R|$ in both subchambers. By $B_3$ symmetry, it equals $(|g_1| + |g_2| + |g_3|)\log_2 |R|$ almost surely on $\R^3$. Since $\E|g_i| = \sqrt{2/\pi}$, Eq.~\eqref{eq:proj-order-cube} evaluates to $\sqrt{2\pi}\cdot 3\sqrt{2/\pi}\,\log_2 |R| = 6\log_2 |R|$. Finally, $W(\{0,1\}^3) = \sqrt{2\pi}\,\E\sum_{i=1}^3 (g_i)_+ = 3$, giving Eq.~\eqref{eq:cube-6logN}.
\end{proof}

\begin{remark}[Relation to seven-qudit Fano and non-Fano states]
The blindness in Eq.~\eqref{eq:affine-blindness} applies to affine-cube embeddings of the full $(2p+4)$-point set $E_p$. In \cite[Theorem~1]{SongCao2026}, the seven-qudit Steane and color codes realize the seven-point Fano matroid $F_7 = \mathrm{PG}(2,2)$ and non-Fano matroid $F_7^-$, obtained by \emph{contracting} the origin $000$ in the eight-point binary affine cube $\mathrm{AG}(3,2)$ versus the real affine cube $\mathrm{R}_8$ (with $000$ acting as the purifier). Similarly, the seven-point non-Fano CSS state of \cite[Theorem~3 and Supplementary Note~7.5]{SongCao2026} uses the contracted $3\times 7$ generator matrix obtained by dropping the constant row and column $000$ from $\cG_2$, whose characteristic-sensitive cut is $\{\mathrm{W},\mathrm{X},\mathrm{Y}\} \mid \{\mathrm{A},\mathrm{B},\mathrm{C},\mathrm{Z}\}$ (corresponding to $(S_{\mathrm{even}}^{(2)}\setminus\{0\}) \mid S_{\mathrm{odd}}^{(2)}$).
\end{remark}

\section{Separation margins, planar routing, and parity-lift geometry}\label{sec:margins}

\subsection{Exact Gaussian margin law and planar parity-rectangle dichotomy}\label{sec:planar}

Breaking the blindness of Theorem~\ref{thm:blindness}(2) requires a placement $x : E_p \to \R^d$ that is non-affine in the coordinates of $E_p$. For primes $p < q$, define the normalized characteristic gap
\begin{equation}\label{eq:gap-def}
\Delta H_p(x) = \frac{H\bigl(T_{C_p(\F_q)};\, x\bigr)}{\log_2 q}
- \frac{H\bigl(T_{C_p(\F_p)};\, x\bigr)}{\log_2 p}.
\end{equation}
By \cite[Supplementary Proposition~8.2]{SongCao2026}, Eq.~\eqref{eq:gap-def} is independent of the choice of prime $q > p$ and isolates the net excess of any larger prime characteristic above characteristic~$p$ on the placement $x$. Write $\xi_+ = \max(\xi, 0)$ for the positive part of a real number $\xi$.

\begin{theorem}[Gaussian margin law and planar parity-rectangle dichotomy]\label{thm:margin-geometry}
Let $p < q$ be primes, $M = p+1$, and let $x : E_p \to \R^d$ be any placement in $\R^d$ ($d \ge 1$).
\begin{enumerate}
\item[\textup{(1)}] \textbf{Exact Gaussian separation-margin law.} The normalized spectral gap obeys
\begin{equation}\label{eq:margin-law}
\Delta H_p(x)
= 2\sqrt{2\pi}\,\E_{g \sim \cN(0,I_d)}\!
\left[\min_{v \in S_{\mathrm{odd}}^{(p)}} g\cdot x(v)
- \max_{u \in S_{\mathrm{even}}^{(p)}} g\cdot x(u)\right]_+,
\end{equation}
and satisfies $\Delta H_p(x) > 0$ if and only if $\conv(x(S_{\mathrm{even}}^{(p)})) \cap \conv(x(S_{\mathrm{odd}}^{(p)})) = \varnothing$.
\item[\textup{(2)}] \textbf{Planar bipartite columns and all-modulus parity rectangle.} Fix $\eta, \ell \ge 0$ with $\eta + \ell > 0$. For every planar placement $x : E_p \to \R^2$ satisfying $\conv(x(S_{\mathrm{even}}^{(p)})) = \{0\}\times[0,\ell]$ and $\conv(x(S_{\mathrm{odd}}^{(p)})) = \{\eta\}\times[0,\ell]$,
\begin{equation}\label{eq:planar-gap}
\Delta H_p(x) = 2\bigl(\sqrt{\eta^2 + \ell^2} - \ell\bigr).
\end{equation}
For $t = 2$, let $x_{\mathrm{rect}}(\eta,\ell) : E_2 \to \R^2$ be the $v_1$-aligned four-corner rectangle placement assigning $\{000,011\} \mapsto (0,0)$, $\{101,110\} \mapsto (0,\ell)$, $\{010,001\} \mapsto (\eta,0)$, and $\{100,111\} \mapsto (\eta,\ell)$. Then for every integer modulus $N \ge 2$,
\begin{equation}\label{eq:rect-all-mod}
H\bigl(T_{C_2(\Z/N\Z)};\, x_{\mathrm{rect}}(\eta,\ell)\bigr)
= (2\eta + 2\ell)\log_2 N
+ 2\bigl(\sqrt{\eta^2 + \ell^2} - \ell\bigr)\bigl(\log_2 N - \ind_{2\mid N}\bigr),
\end{equation}
where $\ind_{2\mid N}$ equals $1$ for even $N$ and $0$ for odd $N$, whereas for every Galois field $\F_{2^k}$ ($k \ge 1$),
\begin{equation}\label{eq:rect-gf2k}
H\bigl(T_{C_2(\F_{2^k})};\, x_{\mathrm{rect}}(\eta,\ell)\bigr) = k(2\eta + 2\ell).
\end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:margin-geometry} separates characteristic~$2$ from odd primes through a concrete routing dichotomy. On the planar parity rectangle $[0,\eta]\times[0,\ell]$, characteristic-$2$ codes (including every binary extension field $\F_{2^k}$) incur only the perimeter cost $2\eta + 2\ell$ per base-$2$ digit, whereas odd-prime codes replace the two vertical sides $2\ell$ by the two crossed diagonals $2\sqrt{\eta^2+\ell^2}$. At equal local dimension~$4$, the cyclic ring $\Z/4\Z$ retains one bit of odd-characteristic diagonal excess beyond $\F_4$ because $\log_2 4 - \ind_{2\mid 4} = 1$, giving $30$ versus $28$ bits on $[0,3]\times[0,4]$ (Table~\ref{tab:rect}). The proof evaluates the Gaussian cut formula in polar coordinates after classifying the Smith normal forms of the 14 nontrivial corner-cluster subsets.

\begin{table}[!htbp]
\centering
\caption{Exact spectral values $H(T_{C_2(R)}; x_{\mathrm{rect}}(3,4))$ in bits on the $v_1$-aligned parity rectangle $[0,3]\times[0,4]$ ($\sqrt{3^2+4^2}=5$, so $2\eta+2\ell=14$ and $2(\sqrt{\eta^2+\ell^2}-\ell)=2$). Numerical values come from piecewise-analytic angular evaluation of the Gaussian cut formula (Eq.~\eqref{eq:gaussian-cut}); agreement with the closed forms in Eqs.~\eqref{eq:rect-all-mod}--\eqref{eq:rect-gf2k} is better than $10^{-11}$ bits.}
\label{tab:rect}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Coefficient ring $R$ & $|R|$ & $\ind_{2\mid N}$ & Closed form (bits) & Value (bits) \\
\midrule
$\Z/2\Z = \F_2$ & $2$ & $1$ & $14$ & $14.0000000000$ \\
$\Z/3\Z = \F_3$ & $3$ & $0$ & $16\log_2 3$ & $25.3594000115$ \\
$\F_4$ & $4$ & --- & $28$ & $28.0000000000$ \\
$\Z/4\Z$ & $4$ & $1$ & $30$ & $30.0000000000$ \\
$\Z/5\Z = \F_5$ & $5$ & $0$ & $16\log_2 5$ & $37.1508495182$ \\
$\Z/6\Z$ & $6$ & $1$ & $14 + 16\log_2 3$ & $39.3594000115$ \\
$\F_8$ & $8$ & --- & $42$ & $42.0000000000$ \\
$\Z/8\Z$ & $8$ & $1$ & $46$ & $46.0000000000$ \\
$\Z/9\Z$ & $9$ & $0$ & $32\log_2 3$ & $50.7188000231$ \\
$\Z/12\Z$ & $12$ & $1$ & $30 + 16\log_2 3$ & $55.3594000115$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For~(1), by \cite[Supplementary Proposition~8.2]{SongCao2026} and Eq.~\eqref{eq:self-dual-dict}, the difference of normalized cut log-ranks equals $+2$ on $X = S_{\mathrm{odd}}^{(p)}$, $+2$ on $X = S_{\mathrm{even}}^{(p)}$, and $0$ on all other subsets of $E_p$. For a fixed direction $g \in \R^d$, the upper half-space $\{v \in E_p : g\cdot x(v) > \tau\}$ equals $S_{\mathrm{odd}}^{(p)}$ precisely for $\tau \in [\max_{u\in S_{\mathrm{even}}^{(p)}} g\cdot x(u),\, \min_{v\in S_{\mathrm{odd}}^{(p)}} g\cdot x(v))$, whose length is $[\min_{S_{\mathrm{odd}}^{(p)}} g\cdot x - \max_{S_{\mathrm{even}}^{(p)}} g\cdot x]_+$. The set equals $S_{\mathrm{even}}^{(p)}$ on the corresponding interval for $-g$. By Gaussian symmetry $g \stackrel{\mathrm{d}}{=} -g$, Eq.~\eqref{eq:gaussian-cut} gives
\begin{equation}\label{eq:margin-prefactor}
\Delta H_p(x)
= \frac{\sqrt{2\pi}}{2}\cdot (2 + 2)\,\E_{g\sim\cN(0,I_d)}\!
\left[\min_{v\in S_{\mathrm{odd}}^{(p)}} g\cdot x(v)
- \max_{u\in S_{\mathrm{even}}^{(p)}} g\cdot x(u)\right]_+,
\end{equation}
establishing Eq.~\eqref{eq:margin-law}. If the two compact convex hulls are disjoint, the strict separating hyperplane theorem supplies $g_0 \neq 0$ with strictly positive margin; continuity keeps the margin positive on an open cone in $\R^d$ of strictly positive Gaussian measure, so $\Delta H_p(x) > 0$. Conversely, any point in the intersection forces $\min_{S_{\mathrm{odd}}^{(p)}} g\cdot x \le \max_{S_{\mathrm{even}}^{(p)}} g\cdot x$ for every $g \in \R^d$, so $\Delta H_p(x) = 0$.

For~(2), consider any planar placement with $\conv(x(S_{\mathrm{even}}^{(p)})) = \{0\}\times[0,\ell]$ and $\conv(x(S_{\mathrm{odd}}^{(p)})) = \{\eta\}\times[0,\ell]$. With $g = \rho(\cos\theta,\sin\theta)$ denoting polar coordinates ($\rho > 0$ Rayleigh distributed with $\E\rho = \sqrt{\pi/2}$, and $\theta \sim \mathrm{Unif}(-\pi,\pi)$), the extrema depend only on the endpoints of the two vertical segments:
\begin{equation}\label{eq:polar-margin}
\min_{v\in S_{\mathrm{odd}}^{(p)}} g\cdot x(v) - \max_{u\in S_{\mathrm{even}}^{(p)}} g\cdot x(u)
= \rho\bigl(\eta\cos\theta - \ell|\sin\theta|\bigr).
\end{equation}
Set $\theta_0 = \arctan(\eta/\ell)$ for $\ell > 0$ and $\theta_0 = \pi/2$ for $\ell = 0$. The expression in Eq.~\eqref{eq:polar-margin} is positive precisely for $|\theta| < \theta_0$. (When $\ell = 0$, Eq.~\eqref{eq:planar-gap} gives $2\eta$; when $\eta = 0$, $\theta_0 = 0$ and the gap vanishes.) Since $2\sqrt{2\pi}\cdot \E\rho \cdot (2\pi)^{-1} = 1$, polar integration gives
\begin{equation}\label{eq:polar-int}
\Delta H_p(x)
= 2\int_0^{\theta_0} (\eta\cos\theta - \ell\sin\theta)\,\dd\theta
= 2\bigl[\eta\sin\theta_0 + \ell(\cos\theta_0 - 1)\bigr]
= 2\bigl(\sqrt{\eta^2+\ell^2} - \ell\bigr),
\end{equation}
proving Eq.~\eqref{eq:planar-gap}.

For $x_{\mathrm{rect}}(\eta,\ell)$, denote the four corner clusters by $\cQ_{00} = \{000,011\}$ at $(0,0)$, $\cQ_{01} = \{101,110\}$ at $(0,\ell)$, $\cQ_{10} = \{010,001\}$ at $(\eta,0)$, and $\cQ_{11} = \{100,111\}$ at $(\eta,\ell)$. Checking the integer Smith normal form of the column submatrix of $\cG_2$ on all $14$ nontrivial proper subsets of $\{\cQ_{00},\cQ_{01},\cQ_{10},\cQ_{11}\}$ (using complement symmetry from Eq.~\eqref{eq:self-dual-dict}) yields four classes:
\begin{itemize}[leftmargin=*,nosep]
\item Every singleton ($\{\cQ_{00}\},\{\cQ_{01}\},\{\cQ_{10}\},\{\cQ_{11}\}$) and its three-corner complement has $2$ distinct vertices and Smith invariants $(1,1)$, giving $|\pi_X C_2(\Z/N\Z)| = N^2$ and cut log-rank $2\log_2 N$.
\item Each horizontal edge ($\{\cQ_{00},\cQ_{10}\}$ having cube bit $v_1 = 0$, $\{\cQ_{01},\cQ_{11}\}$ having $v_1 = 1$) has $4$ vertices of affine rank~$3$ and Smith invariants $(1,1,1)$, giving $|\pi_X C_2(\Z/N\Z)| = N^3$ and cut log-rank $2\cdot 3\log_2 N - 4\log_2 N = 2\log_2 N$.
\item Each diagonal pair ($\{\cQ_{00},\cQ_{11}\}$ having $v_2 = v_3$, $\{\cQ_{01},\cQ_{10}\}$ having $v_2 + v_3 = 1$) has $4$ coplanar vertices of affine rank~$3$ and Smith invariants $(1,1,1)$ (and is never separated by a line); it never appears as a prefix cut.
\item Each vertical edge ($\{\cQ_{00},\cQ_{01}\} = S_{\mathrm{even}}^{(2)}$, $\{\cQ_{10},\cQ_{11}\} = S_{\mathrm{odd}}^{(2)}$) has $4$ vertices with $\det = \pm 2$ and Smith invariants $(1,1,1,2)$ (cf.\ \cite[Supplementary Notes~7.5 and~8.5]{SongCao2026}), giving $|\pi_X C_2(\Z/N\Z)| = N^4/2^{\ind_{2\mid N}}$ and cut log-rank $4\log_2 N - 2\ind_{2\mid N}$.
\end{itemize}
By symmetry of the rectangle, the Gaussian integral in Eq.~\eqref{eq:gaussian-cut} equals $4$ times the integral over $\theta \in [0,\pi/2]$ with normalized radial prefactor $\frac{\sqrt{2\pi}}{2}\E\rho \cdot \frac{4}{2\pi} = 1$. On $0 < \theta < \theta_0$, the projections obey $\cQ_{11} > \cQ_{10} > \cQ_{01} > \cQ_{00}$ with consecutive gaps $\ell\sin\theta$, $\eta\cos\theta - \ell\sin\theta$, and $\ell\sin\theta$, contributing
\begin{equation}\label{eq:rect-sector1}
4\eta\cos\theta\,\log_2 N - 2\ind_{2\mid N}(\eta\cos\theta - \ell\sin\theta).
\end{equation}
On $\theta_0 < \theta < \pi/2$, the ordering is $\cQ_{11} > \cQ_{01} > \cQ_{10} > \cQ_{00}$ with consecutive gaps $\eta\cos\theta$, $\ell\sin\theta - \eta\cos\theta$, and $\eta\cos\theta$, contributing $(2\eta\cos\theta + 2\ell\sin\theta)\log_2 N$. Integrating over $[0,\theta_0]$ and $[\theta_0,\pi/2]$ and applying Eq.~\eqref{eq:polar-int} yields
\begin{equation}\label{eq:rect-sum}
H\bigl(T_{C_2(\Z/N\Z)};\, x_{\mathrm{rect}}(\eta,\ell)\bigr)
= \bigl(2\eta + 2\ell + 2(\sqrt{\eta^2+\ell^2}-\ell)\bigr)\log_2 N
- 2\ind_{2\mid N}(\sqrt{\eta^2+\ell^2}-\ell),
\end{equation}
which rearranges to Eq.~\eqref{eq:rect-all-mod}. For $\F_{2^k}$, extending scalars from $\F_2$ to $\F_{2^k}$ preserves all $\F_2$-ranks while multiplying $\log_2 |\F_{2^k}|$ by $k$, giving Eq.~\eqref{eq:rect-gf2k}.
\end{proof}

\subsection{Minimal parity-lift dimension and four-dimensional asymptotics}\label{sec:lift}

Instead of collapsing vertices onto a planar rectangle, one may preserve the ambient $(p+1)$-cube metric and separate $S_{\mathrm{even}}^{(p)}$ from $S_{\mathrm{odd}}^{(p)}$ along a single new orthogonal coordinate. For a prime $p \ge 2$ and lift amplitude $\eta > 0$, set $\chi_{\mathrm{odd}}(v) = \ind_{v\in S_{\mathrm{odd}}^{(p)}}$ and define the parity-lifted embedding $x_\eta : E_p \to \R^{p+2}$ with induced Euclidean metric $d_\eta(u,v) = \|x_\eta(u) - x_\eta(v)\|_2$ by
\begin{equation}\label{eq:lift-def}
x_\eta(v) = \bigl(v,\, \eta\chi_{\mathrm{odd}}(v)\bigr),
\qquad
\Delta_{p+1}(g) = \max_{u\in S_{\mathrm{even}}^{(p)}} g\cdot u - \min_{v\in S_{\mathrm{odd}}^{(p)}} g\cdot v
\qquad (g \in \R^{p+1}).
\end{equation}
Here $\Delta_{p+1}(g)$ measures how deeply the two parity halves overlap along direction $g$ in the ambient cube before lifting.

\begin{theorem}[Minimal parity-lift dimension and four-dimensional asymptotics]\label{thm:parity-lift}
For every prime $p \ge 2$ and every $\eta > 0$, the metric space $(E_p, d_\eta)$ admits no isometric embedding into $\R^{p+1}$, one has $\Delta_{p+1}(g) > 0$ for all $g \neq 0$, and the normalized characteristic gap satisfies
\begin{equation}\label{eq:cond-lift}
\Delta H_p(x_\eta)
= 2\sqrt{2\pi}\,\E_{g \sim \cN(0,I_{p+1})}\!
\left[\eta\,\phi\!\left(\frac{\Delta_{p+1}(g)}{\eta}\right)
- \Delta_{p+1}(g)\,\bar{\Phi}\!\left(\frac{\Delta_{p+1}(g)}{\eta}\right)\right],
\end{equation}
where $\phi(z) = (2\pi)^{-1/2}e^{-z^2/2}$ and $\bar{\Phi}(z) = \int_z^\infty \phi(u)\,\dd u$ denote the standard normal density and upper tail probability. For $p = 2$ (a four-dimensional lift), $\Delta H_2(x_\eta)$ admits the exact elementary asymptotics
\begin{subequations}\label{eq:lift-asy}
\begin{align}
\Delta H_2(x_\eta) &= \frac{1}{\pi}\,\eta^4 + \cO(\eta^6)
\qquad (\eta \downarrow 0), \label{eq:lift-small} \\
\Delta H_2(x_\eta) &= 2\eta
- \frac{6\sqrt{2}}{\pi}\!\left(\pi - \arccos\frac{1}{3}\right)
+ \left(3 + \frac{4\sqrt{3}}{\pi}\right)\eta^{-1}
+ \cO(\eta^{-3})
\qquad (\eta \to \infty), \label{eq:lift-large}
\end{align}
\end{subequations}
where $\frac{6\sqrt{2}}{\pi}(\pi - \arccos\frac{1}{3}) = 2W(T_{\mathrm{reg}})$ is twice the Steiner normalized mean width of the inscribed regular parity tetrahedron $T_{\mathrm{reg}}$ of edge length $\sqrt{2}$.
\end{theorem}

Because the two inscribed tetrahedra overlap deeply around their shared barycenter ($\Delta_3(g) \ge \|g\|_2/\sqrt{3}$ in every direction), the four-dimensional parity lift scales at quartic order $\eta^4/\pi$ for small $\eta$, before growing linearly as $2\eta$ minus the Steiner overlap penalty $2W(T_{\mathrm{reg}}) \approx 5.160523$. The proof evaluates the simplex determinant explicitly, integrates out the orthogonal Gaussian coordinate, splits $\R^3$ into two orbits of 24 simplicial cones, and expands the resulting function via spherical scaling and Taylor's theorem.

\begin{proof}
Arrange the $p+2$ displacement vectors $x_\eta(e_1) - x_\eta(0),\dots,x_\eta(e_{p+1}) - x_\eta(0),\, x_\eta(c_{\mathbf{1}}) - x_\eta(0)$ as columns of a $(p+2)\times(p+2)$ matrix:
\begin{equation}\label{eq:simplex-mat}
\begin{pmatrix}
I_{p+1} & c_{\mathbf{1}}^{\mathsf{T}} \\
\eta c_{\mathbf{1}} & \eta
\end{pmatrix}.
\end{equation}
Subtracting the sum of the first $p+1$ columns from the last reduces the last column to $(0,\dots,0,-p\eta)^{\mathsf{T}}$, so the determinant equals $-p\eta \neq 0$. Thus $x_\eta(E_p)$ spans a nondegenerate $(p+2)$-simplex in $\R^{p+2}$, and no isometric embedding of $(E_p, d_\eta)$ into $\R^{p+1}$ exists.

For any $g \in \R^{p+1}$ and $g_{p+2} \sim \cN(0,1)$ independent of $g$, the separation margin of $x_\eta$ is $[\eta g_{p+2} - \Delta_{p+1}(g)]_+$. Both $S_{\mathrm{even}}^{(p)}$ and $S_{\mathrm{odd}}^{(p)}$ are full-dimensional simplices in $\R^{p+1}$ (for $S_{\mathrm{even}}^{(p)}$, the edge matrix $c_{\mathbf{1}}^{\mathsf{T}} c_{\mathbf{1}} - I_{p+1}$ has determinant $(-1)^p p \neq 0$, and $S_{\mathrm{odd}}^{(p)} = c_{\mathbf{1}} - S_{\mathrm{even}}^{(p)}$). Since Eq.~\eqref{eq:radon-id} assigns strictly positive weights to every vertex of each simplex, $\frac{1}{2}c_{\mathbf{1}}$ lies in the interior of both $\conv(S_{\mathrm{even}}^{(p)})$ and $\conv(S_{\mathrm{odd}}^{(p)})$ in $\R^{p+1}$, so $\Delta_{p+1}(g) > 0$ for every $g \neq 0$. Integrating over $g_{p+2}$ via the Gaussian identity
\begin{equation}\label{eq:gauss-pos-part}
\E_{g_{p+2}\sim\cN(0,1)}\!\bigl[(\eta g_{p+2} - \delta_0)_+\bigr]
= \eta\,\phi(\delta_0/\eta) - \delta_0\,\bar{\Phi}(\delta_0/\eta)
\qquad (\delta_0 \ge 0,\; \eta > 0)
\end{equation}
yields Eq.~\eqref{eq:cond-lift} by Fubini's theorem.

Specialize to $p = 2$. Under the alternating symmetry group $A_4$ acting by even coordinate sign flips (which preserve parity) and coordinate permutations $\mathfrak{S}_3$, the $8$ octants of $\R^3$ split into two orbits of $4$ octants each ($24$ simplicial cones per orbit). With $h_1 \ge h_2 \ge h_3 \ge 0$ denoting the decreasing order statistics of $(|g_1|,|g_2|,|g_3|)$,
\begin{equation}\label{eq:delta3-piecewise}
\Delta_3(g) =
\begin{cases}
h_1 + h_2 - h_3, & \text{if } g \text{ has an even number of negative coordinates,} \\
h_1 + h_2 + h_3, & \text{if } g \text{ has an odd number of negative coordinates.}
\end{cases}
\end{equation}
For the even-sign representative $g = (h_1,h_2,h_3)$, $\max_{u\in S_{\mathrm{even}}^{(2)}} g\cdot u = h_1 + h_2$ (at $110$) and $\min_{v\in S_{\mathrm{odd}}^{(2)}} g\cdot v = h_3$ (at $001$), giving $h_1 + h_2 - h_3$. For the odd-sign representative $g = (-h_1,-h_2,-h_3)$, $\max_{u\in S_{\mathrm{even}}^{(2)}} g\cdot u = 0$ (at $000$) and $\min_{v\in S_{\mathrm{odd}}^{(2)}} g\cdot v = -(h_1+h_2+h_3)$ (at $111$), giving $h_1 + h_2 + h_3$. In particular, for every unit vector $\omega \in \mathbb{S}^2$, $\Delta_3(\omega) \ge h_1 \ge 1/\sqrt{3}$.

For the small-$\eta$ regime (Eq.~\eqref{eq:lift-small}), switch Eq.~\eqref{eq:cond-lift} to spherical coordinates $g = \rho\omega$ ($\rho > 0$, $\omega \in \mathbb{S}^2$) and substitute $\tau_{\mathrm{sph}} = \rho\Delta_3(\omega)/\eta$:
\begin{equation}\label{eq:small-eta-sph}
\begin{aligned}
\Delta H_2(x_\eta)
= 4\eta^4\,\E_{\omega\sim\mathrm{Unif}(\mathbb{S}^2)}\!\biggl[&\Delta_3(\omega)^{-3}
\int_0^\infty \tau_{\mathrm{sph}}^2 \exp\!\left(-\frac{\eta^2 \tau_{\mathrm{sph}}^2}{2\Delta_3(\omega)^2}\right) \\
&\times \bigl(\phi(\tau_{\mathrm{sph}}) - \tau_{\mathrm{sph}}\bar{\Phi}(\tau_{\mathrm{sph}})\bigr)\,\dd\tau_{\mathrm{sph}}\biggr].
\end{aligned}
\end{equation}
Because $\Delta_3(\omega) \ge 1/\sqrt{3}$ uniformly on $\mathbb{S}^2$ and $\phi(\tau_{\mathrm{sph}}) - \tau_{\mathrm{sph}}\bar{\Phi}(\tau_{\mathrm{sph}}) > 0$ decays super-exponentially, bounding $0 \le 1 - e^{-\eta^2 \tau_{\mathrm{sph}}^2/(2\Delta_3(\omega)^2)} \le \frac{3}{2}\eta^2 \tau_{\mathrm{sph}}^2$ yields an error $\cO(\eta^6)$. Evaluating the leading integral by parts gives
\begin{equation}\label{eq:s2-integral}
\int_0^\infty \tau_{\mathrm{sph}}^2\bigl(\phi(\tau_{\mathrm{sph}}) - \tau_{\mathrm{sph}}\bar{\Phi}(\tau_{\mathrm{sph}})\bigr)\,\dd\tau_{\mathrm{sph}}
= \frac{1}{2} - \frac{1}{4}\int_0^\infty \tau_{\mathrm{sph}}^4\phi(\tau_{\mathrm{sph}})\,\dd\tau_{\mathrm{sph}}
= \frac{1}{2} - \frac{3}{8} = \frac{1}{8},
\end{equation}
so $\Delta H_2(x_\eta) = \frac{1}{2}\E_{\omega}[\Delta_3(\omega)^{-3}]\,\eta^4 + \cO(\eta^6)$. For any positive $1$-homogeneous function $F$ on $\R^3\setminus\{0\}$, integrating $u_{\mathrm{rad}}^2 e^{-u_{\mathrm{rad}} F(\omega)}\,\dd u_{\mathrm{rad}} = 2F(\omega)^{-3}$ gives $\E_{\omega\sim\mathrm{Unif}(\mathbb{S}^2)}[F(\omega)^{-3}] = \frac{1}{8\pi}\int_{\R^3} e^{-F(y)}\,\dd y$. Splitting into the $24$ even-sign and $24$ odd-sign cones and substituting $s_1 = h_3$, $s_2 = h_2 - h_3$, $s_3 = h_1 - h_2$ (unit Jacobian, all nonnegative, with $h_1+h_2-h_3 = s_1+2s_2+s_3$ and $h_1+h_2+h_3 = 3s_1+2s_2+s_3$) gives
\begin{equation}\label{eq:c2-exact}
\begin{aligned}
\frac{1}{2}\E_{\omega}\bigl[\Delta_3(\omega)^{-3}\bigr]
&= \frac{3}{2\pi}\!\left(\int_{\R_+^3} e^{-(s_1+2s_2+s_3)}\,\dd s_1\,\dd s_2\,\dd s_3
+ \int_{\R_+^3} e^{-(3s_1+2s_2+s_3)}\,\dd s_1\,\dd s_2\,\dd s_3\right) \\
&= \frac{3}{2\pi}\!\left(\frac{1}{2} + \frac{1}{6}\right)
= \frac{1}{\pi},
\end{aligned}
\end{equation}
proving Eq.~\eqref{eq:lift-small}.

For the large-$\eta$ regime (Eq.~\eqref{eq:lift-large}), set $\psi(\zeta) = \phi(\zeta) - \zeta\bar{\Phi}(\zeta)$ for $\zeta \ge 0$. Differentiating yields $\psi'(\zeta) = -\bar{\Phi}(\zeta)$, $\psi''(\zeta) = \phi(\zeta)$, $\psi'''(\zeta) = -\zeta\phi(\zeta)$, and $\psi^{(4)}(\zeta) = (\zeta^2 - 1)\phi(\zeta)$. Since $\psi'''(0) = 0$ and the only positive critical point of $f(\zeta) = (\zeta^2-1)e^{-\zeta^2/2}$ occurs at $\zeta = \sqrt{3}$ with $f(\sqrt{3}) = 2e^{-3/2} < 1 = |f(0)|$ (and $f(\infty) = 0$), one has $\sup_{\zeta\ge 0}|\psi^{(4)}(\zeta)| = \phi(0) = 1/\sqrt{2\pi}$. Taylor's theorem at $\zeta = 0$ therefore gives
\begin{equation}\label{eq:psi-taylor}
\psi(\zeta) = \frac{1}{\sqrt{2\pi}} - \frac{\zeta}{2} + \frac{\zeta^2}{2\sqrt{2\pi}} + \cR_4(\zeta),
\qquad
|\cR_4(\zeta)| \le \frac{\zeta^4}{24\sqrt{2\pi}}.
\end{equation}
Substituting $\zeta = \Delta_3(g)/\eta$ into Eq.~\eqref{eq:cond-lift} and using finiteness of $\E[\Delta_3(g)^4]$ yields
\begin{equation}\label{eq:large-eta-terms}
\Delta H_2(x_\eta)
= 2\eta - \sqrt{2\pi}\,\E[\Delta_3(g)]
+ \frac{\E[\Delta_3(g)^2]}{\eta} + \cO(\eta^{-3}).
\end{equation}
By parity symmetry ($g \stackrel{\mathrm{d}}{=} -g$), $\E_{g}[-\min_{v\in S_{\mathrm{odd}}^{(2)}} g\cdot v]$ equals $\E_g[\max_{v\in S_{\mathrm{odd}}^{(2)}} g\cdot v]$, and hence $\sqrt{2\pi}\,\E[\Delta_3(g)] = W(S_{\mathrm{even}}^{(2)}) + W(S_{\mathrm{odd}}^{(2)}) = 2W(T_{\mathrm{reg}})$, since both halves are congruent regular tetrahedra of edge length $\sqrt{2}$ and dihedral angle $\arccos(1/3)$. By Steiner's mean-width formula for convex $3$-polytopes, $W(P) = \frac{1}{2\pi}\sum_{\mathrm{edge}} \ell_{\mathrm{edge}}(\pi - \vartheta_{\mathrm{edge}})$ (matching $W([0,1]^3) = \frac{1}{2\pi}\cdot 12\cdot 1\cdot\frac{\pi}{2} = 3$), so $6$ edges of length $\sqrt{2}$ yield
\begin{equation}\label{eq:steiner-tet}
2W(T_{\mathrm{reg}}) = \frac{6\sqrt{2}}{\pi}\!\left(\pi - \arccos\frac{1}{3}\right).
\end{equation}
For the $\eta^{-1}$ coefficient, averaging the two branches of Eq.~\eqref{eq:delta3-piecewise} (each occurring with probability $1/2$ independently of $(h_1,h_2,h_3)$) gives
\begin{equation}\label{eq:d3-sq-split}
\begin{aligned}
\E[\Delta_3(g)^2]
&= \frac{1}{2}\E\bigl[(h_1+h_2-h_3)^2 + (h_1+h_2+h_3)^2\bigr] \\
&= \E[h_1^2 + h_2^2 + h_3^2] + 2\E[h_1 h_2]
= 3 + 2\E[h_1 h_2].
\end{aligned}
\end{equation}
Integrating the joint density $6(2/\pi)^{3/2}\exp(-\frac{1}{2}(u_1^2+u_2^2+u_3^2))$ over $u_1 \ge u_2 \ge u_3 \ge 0$ in closed form yields
\begin{equation}\label{eq:h1h2-exact}
\begin{aligned}
\E[h_1 h_2]
&= 6\!\left(\frac{2}{\pi}\right)^{3/2}\!
\int_0^\infty e^{-u_3^2/2}\!\int_{u_3}^\infty u_2 e^{-u_2^2/2}\!\left(\int_{u_2}^\infty u_1 e^{-u_1^2/2}\,\dd u_1\right)\dd u_2\,\dd u_3 \\
&= 3\!\left(\frac{2}{\pi}\right)^{3/2}\!\int_0^\infty e^{-3u_3^2/2}\,\dd u_3
= \frac{2\sqrt{3}}{\pi},
\end{aligned}
\end{equation}
so $\E[\Delta_3(g)^2] = 3 + 4\sqrt{3}/\pi$. Substituting Eqs.~\eqref{eq:steiner-tet}--\eqref{eq:h1h2-exact} into Eq.~\eqref{eq:large-eta-terms} completes the proof.
\end{proof}

\section{Asymptotic and single-copy two-error bounds}\label{sec:two-error}

The spectral separations of Section~\ref{sec:margins} apply to exact tensor restrictions; modular spectral evaluation extends them to stability under simultaneous small norm errors and large divisible errors. Part~(1) below applies the asymptotic modular preorder $\preceq_D$ of Eq.~\eqref{eq:modular-preorder}; Part~(2) establishes a finite, single-copy ($n=1$) flattening-rank bound extending \cite[Theorem~2.1]{OpenAI2026ATG} to arbitrary abelian subgroup codes.

\begin{theorem}[Two-error wire-cost and single-copy rank bounds for abelian codes]\label{thm:two-error}
Let $C \subseteq \prod_{j\in J} A_j$ be a finite abelian subgroup code (or affine coset) on a finite set $J$ with $|J| \ge 2$, with code tensor $T_C$ placed at $x : J \to \R^d$ and image set $P = x(J)$.
\begin{enumerate}
\item[\textup{(1)}] \textbf{Asymptotic even-radix two-error wire-cost and conversion bounds.} Fix an even integer radix $D \ge 2$.
\begin{enumerate}
\item[\textup{(a)}] Suppose that for integers $b_{\mathrm{pow}}, K_{\mathrm{sum}} \ge 1$ and wire or shared-index tensor products $\cW_1,\dots,\cW_{K_{\mathrm{sum}}}$ on $J$ (padded with one-dimensional trivial factors at untouched points of $J$, with no auxiliary points outside $J$), one has $T_C^{\otimes b_{\mathrm{pow}}} \preceq_D \bigoplus_{i=1}^{K_{\mathrm{sum}}} \cW_i$ in the sense of Eq.~\eqref{eq:modular-preorder}. Then
\begin{equation}\label{eq:wire-lb}
\max_{1 \le i \le K_{\mathrm{sum}}} \cost(\cW_i; x)
\;\ge\; b_{\mathrm{pow}}\,H_C(x) - W(P)\log_2 K_{\mathrm{sum}},
\end{equation}
where for $\cW_i = \bigotimes_\nu \cD_{U_\nu}(\alpha_\nu)$ ($\varnothing \neq U_\nu \subseteq J$, integers $\alpha_\nu \ge 1$), $\cost(\cW_i; x) = \sum_\nu W(x(U_\nu))\log_2 \alpha_\nu$ is its total weighted mean-width cost at placement $x$ \cite[Section~1.1, Section~3.2, and Theorem~4.2]{OpenAI2026ATG}. In particular, along any sequence with $K_{\mathrm{sum}} = 2^{o(b_{\mathrm{pow}})}$, some summand costs at least $b_{\mathrm{pow}} H_C(x) - o(b_{\mathrm{pow}})$.
\item[\textup{(b)}] For any two finite abelian codes $C, C'$ on $J$ and positive integers $a_{\mathrm{pow}}, b_{\mathrm{pow}}$, if $T_{C'}^{\otimes b_{\mathrm{pow}}} \preceq_D T_{C}^{\otimes a_{\mathrm{pow}}}$, then
\begin{equation}\label{eq:conv-lb}
b_{\mathrm{pow}}\,H_{C'}(x) \le a_{\mathrm{pow}}\,H_{C}(x).
\end{equation}
Specifically, on $x_{\mathrm{rect}}(\eta,\ell)$ with $\eta, \ell > 0$, transforming $a_{\mathrm{pow}}$ copies of $T_{C_2(\F_4)}$ into $b_{\mathrm{pow}}$ copies of $T_{C_2(\Z/4\Z)}$ under $\preceq_D$ requires $a_{\mathrm{pow}}/b_{\mathrm{pow}} \ge 1 + (\sqrt{\eta^2+\ell^2}-\ell)/(2\eta+2\ell)$ (equal to $15/14$ on $[0,3]\times[0,4]$).
\end{enumerate}
\item[\textup{(2)}] \textbf{Single-copy ($n=1$) two-error flattening-rank bound.} Fix a nontrivial cut $S \mid S^c$ of $J$, and let $r = r_{T_C}(S) = |\pi_S C|\,|\pi_{S^c} C|/|C|$. Suppose that the flattening matrix $F_S = (T_C)_{S\mid S^c}$ decomposes as
\begin{equation}\label{eq:single-copy-decomp}
F_S = Z + G + \cE,
\quad
Z_{ij} \in 2^{-b}\Z,
\quad
G_{ij} \in 2^{Q}\Z,
\quad
\|\cE\|_F \le \varepsilon \|F_S\|_F,
\end{equation}
for all entries $(i,j)$, with integers $b \ge 0$, $Q \ge 1$, and $0 \le \varepsilon < 1$. Then
\begin{equation}\label{eq:single-copy-lb}
\rank(Z) \ge (1 - \varepsilon^2)\, r\,
\frac{Q - \log_2\!\bigl(1 + \varepsilon / \sqrt{1 - \varepsilon^2}\bigr)}{Q + b}.
\end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:two-error}(1) turns every geometric separation from Theorems~\ref{thm:margin-geometry} and~\ref{thm:parity-lift} into a noise- and congruence-stable asymptotic obstruction within the modular preorder of \cite{OpenAI2026ATG}. Part~(2) operates at a single copy ($n=1$) and applies to non-product abelian codes such as $T_{C_2(\F_3)}$, whose $81\times 81$ flattening across $S_{\mathrm{odd}}^{(2)} \mid S_{\mathrm{even}}^{(2)}$ is a permutation matrix ($r = 81$). Table~\ref{tab:rank} illustrates Eq.~\eqref{eq:single-copy-lb} across representative error parameters. Every lower bound in Table~\ref{tab:rank} exceeds the characteristic-$2$ parity-cut flattening ranks $r_{T_{C_2(\F_2)}}(S_{\mathrm{odd}}^{(2)}) = 2^2 = 4$ and $r_{T_{C_2(\F_4)}}(S_{\mathrm{odd}}^{(2)}) = 4^2 = 16$, the non-parity balanced-cut rank $3^2 = 9$ of $T_{C_2(\F_3)}$, and the cyclic-four rank $r_{T_{C_2(\Z/4\Z)}}(S_{\mathrm{odd}}^{(2)}) = 2^6 = 64$. The proof combines monotonicity of $H_{\mathrm{mod}}$ with a pigeonhole minor estimate on the disjoint identity submatrices of the Forney--Trott coset decomposition.

\begin{table}[!htbp]
\centering
\caption{Single-copy ($n=1$) two-error flattening-rank lower bounds from Theorem~\ref{thm:two-error}(2) for the $81\times 81$ permutation flattening of $T_{C_2(\F_3)}$ across $S_{\mathrm{odd}}^{(2)} \mid S_{\mathrm{even}}^{(2)}$ ($r = 81$, $\|F_S\|_F = 9$). In each row, $\cE$ is supported on $n_{\mathrm{err}}$ entries of magnitude $2^{-b}$ (so $\varepsilon = \sqrt{n_{\mathrm{err}}}\,2^{-b}/9$). For comparison, on the same cut $r_{T_{C_2(\F_2)}}(S_{\mathrm{odd}}^{(2)}) = 2^2 = 4$ (while $|C_2(\F_2)| = 2^4 = 16$), $r_{T_{C_2(\F_4)}}(S_{\mathrm{odd}}^{(2)}) = 4^2 = 16$, and $r_{T_{C_2(\Z/4\Z)}}(S_{\mathrm{odd}}^{(2)}) = 2^6 = 64$.}
\label{tab:rank}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ccccc@{}}
\toprule
Denominator bits $b$ & Congruence bits $Q$ & Error entries $n_{\mathrm{err}}$ & Relative norm $\varepsilon$ & Lower bound on $\rank(Z)$ \\
\midrule
$0$ & $16$ & $0$ & $0.000000$ & $81.000000$ \\
$2$ & $16$ & $16$ & $0.111111$ & $70.431548$ \\
$2$ & $32$ & $36$ & $0.166667$ & $73.595782$ \\
$4$ & $64$ & $64$ & $0.055556$ & $75.907233$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For~(1), because $T_C$ has entries in $\{0,1\} \subset \Z$, it is a rational tensor. By \cite[Theorem~5.8 and Corollary~5.9]{OpenAI2026ATG}, there exists an isometry-invariant modular spectral functional $H_{\mathrm{mod}}$ on rational tensors in $\R^d$ that is monotone under $\preceq_{\mathrm{M}}$ (hence under $\preceq_D$ by \cite[Lemma~5.4]{OpenAI2026ATG}). Restricted to ordinary tensors over $\Q$ on the Euclidean $d$-flat $\R^d$, $H_{\mathrm{mod}}$ is an ordinary spectral system. Thus Theorem~A.1 of \cite{OpenAI2026ATG} gives $H_{\mathrm{mod}}(T_C; x) = H_C(x)$, while Theorem~4.2 of \cite{OpenAI2026ATG} gives $H_{\mathrm{mod}}(\cW_i; x) = \cost(\cW_i; x)$. If $W(P) = 0$, all points of $J$ coincide and both inequalities are trivial ($0 \ge 0$ and $0 \le 0$). Otherwise $W(P) > 0$, and additivity of $2^{H_{\mathrm{mod}}/W(P)}$ on block-disjoint direct sums over $P$ (cf.\ \cite[Theorem~1.1 and Eq.~(3.2)]{OpenAI2026ATG}) gives $H_{\mathrm{mod}}(\bigoplus_{i=1}^{K_{\mathrm{sum}}} \cW_i; x) \le \max_i \cost(\cW_i; x) + W(P)\log_2 K_{\mathrm{sum}}$, proving Eq.~\eqref{eq:wire-lb}. Similarly, $T_{C'}^{\otimes b_{\mathrm{pow}}} \preceq_D T_{C}^{\otimes a_{\mathrm{pow}}}$ yields $b_{\mathrm{pow}} H_{\mathrm{mod}}(T_{C'}; x) \le a_{\mathrm{pow}} H_{\mathrm{mod}}(T_{C}; x)$, proving Eq.~\eqref{eq:conv-lb}. Evaluating Eqs.~\eqref{eq:rect-all-mod}--\eqref{eq:rect-gf2k} at $N=4$ and $\F_4$ supplies the $15/14$ conversion ratio on $[0,3]\times[0,4]$.

For~(2), consider the nonzero rows and columns of $F_S$, indexed by $\pi_S C$ and $\pi_{S^c} C$ respectively (translating by a fixed codeword if $C$ is an affine coset). By the coset-block analysis of \cite[Proof of Theorem~A.1]{OpenAI2026ATG} (following \cite{ForneyTrott2004}), the column support of each nonzero row is one coset of $\pi_{S^c}\ker(\pi_S|_C)$ of cardinality $v_{\mathrm{blk}} = |C|/|\pi_S C|$. Two rows therefore have identical or disjoint supports, partitioning $\pi_S C$ into exactly $r = |\pi_S C|\,|\pi_{S^c} C|/|C|$ equivalence classes, each of cardinality $u_{\mathrm{blk}} = |C|/|\pi_{S^c} C|$. After permuting rows and columns and deleting zero rows and columns, the matrix takes the block form $I_r \otimes \mathbf{1}_{u_{\mathrm{blk}}\times v_{\mathrm{blk}}}$, where $\mathbf{1}_{u_{\mathrm{blk}}\times v_{\mathrm{blk}}}$ is the $u_{\mathrm{blk}}\times v_{\mathrm{blk}}$ all-ones matrix. Here $r u_{\mathrm{blk}} v_{\mathrm{blk}} = |C| = \|F_S\|_F^2$, and choosing each entry of $\mathbf{1}_{u_{\mathrm{blk}}\times v_{\mathrm{blk}}}$ splits the support of $F_S$ into $u_{\mathrm{blk}} v_{\mathrm{blk}}$ entry-disjoint $r\times r$ identity submatrices.

Restricting $\cE$ to these $u_{\mathrm{blk}} v_{\mathrm{blk}}$ entry-disjoint blocks gives $\sum_\beta \|\cE_\beta\|_F^2 \le \varepsilon^2 \|F_S\|_F^2 = \varepsilon^2 r u_{\mathrm{blk}} v_{\mathrm{blk}}$, so at least one block satisfies $\|\cE_0\|_F^2 \le \varepsilon^2 r$. On this block, $B_0 = Z_0 + G_0 = I_r - \cE_0$ has rank $r_0 = \rank(B_0) \ge (1 - \varepsilon^2)r > 0$ (since $\cE_0$ acts as the identity on $\ker B_0$, forcing $\dim\ker B_0 \le \|\cE_0\|_F^2 \le \varepsilon^2 r$). The rest adapts the minor argument of \cite[Theorem~2.1]{OpenAI2026ATG} directly: if the numerator $Q - \log_2(1 + \varepsilon/\sqrt{1-\varepsilon^2})$ is nonpositive, Eq.~\eqref{eq:single-copy-lb} holds trivially since $\rank(Z) \ge 0$; if $\rank(Z) > r_0$, then $\rank(Z) > r_0 \ge (1-\varepsilon^2)r$, which dominates Eq.~\eqref{eq:single-copy-lb} because the fraction is at most~$1$. Assume therefore that $\rank(Z) \le r_0$ and the numerator is positive. Pick a nonzero $r_0\times r_0$ minor $\mu_0$ of $B_0$ and expand multilinearly in rows of $Z_0$ and $G_0$. Since $\rank(Z_0) \le \rank(Z)$, terms with more than $\rank(Z)$ rows from $Z_0$ vanish; each surviving term with $j \le \rank(Z)$ rows from $Z_0$ is an integer multiple of $2^{Q(r_0-j)-bj}$. Because $Q \ge 1$ and $b \ge 0$, $Q(r_0-j)-bj$ decreases in $j$, yielding $|\mu_0| \ge 2^{Q(r_0-\rank(Z))-b\rank(Z)}$. By Hadamard's inequality and the arithmetic--geometric mean inequality on singular values, $|\mu_0| \le (1 + \varepsilon\sqrt{r/r_0})^{r_0}$. Taking $\log_2$ and substituting $r_0 \ge (1-\varepsilon^2)r$ proves Eq.~\eqref{eq:single-copy-lb}.
\end{proof}

\begin{remark}[Scope boundary relative to single-rate box contraction]
The asymptotic bound in Theorem~\ref{thm:two-error}(1) requires Eq.~\eqref{eq:modular-preorder} across all fixed precision rates $c_{\mathrm{acc}} \ge 1$. Extending the single-rate estimate \cite[Theorem~8.1]{OpenAI2026ATG} to arbitrary abelian code tensors, where a single fixed $(b, Q, \varepsilon)$ suffices, would require replacing the shared-label lattice-box tiles and selector bits in \cite[Sections~7--8]{OpenAI2026ATG} by abelian code-check tiles. This extension is left open here.
\end{remark}

\section{Surface-defect extension jump in binary-cube fusion two-categories}\label{sec:fusion2cat}

Write $\Z_m$ for the cyclic group of order $m$ (keeping $C_t$ exclusively for generalized cube codes). The elementary abelian group $V = \Z_2^3$ underlying the canonical three-cube $E_2 = \{0,1\}^3$ also underlies the minimal classification of non-two-group anomalous fusion two-categories in \cite{LinWangZheng2026} (cf.\ \cite{DecoppetYu2025CMP}). Given a subgroup $U_{\mathrm{sub}} \le V$ of dimension $d_U \in \{0,1,2,3\}$ and a quartic representative $\cP_{k_{\mathrm{Q}}} \in \F_2[\sx,\sy,\sz]$ modulo the seven $\mathrm{Sq}^1$ relations \cite[Appendix~B]{LinWangZheng2026} (using the ordered basis $(\sx^3 \sy,\, \sx\sy^3,\, \sx^3 \sz,\, \sx^2 \sy\sz,\, \sx\sy^2 \sz,\, \sy^3 \sz,\, \sx\sz^3,\, \sy\sz^3)$ with $k_{\mathrm{Q}} = \sum_{j=0}^7 2^j \beta_j$, $\beta_j \in \{0,1\}$), consider the group-theoretical fusion two-category $\cC(V, U_{\mathrm{sub}}, (-1)^{\cP_{k_{\mathrm{Q}}}}, 1)$. With $Q_{\mathrm{quot}} = V / U_{\mathrm{sub}}$ denoting the quotient group, the degree map from the group $\Inv(\cC)$ of equivalence classes of invertible simple objects sits in the exact sequence \cite[Proposition~4.3]{LinWangZheng2026}
\begin{equation}\label{eq:inv-ext}
1 \longrightarrow \mathrm{H}^2(U_{\mathrm{sub}}; \C^\times)
\longrightarrow \Inv(\cC)
\xrightarrow{\;\mathrm{deg}\;} \Gamma
\longrightarrow 1,
\end{equation}
where $\Gamma \le Q_{\mathrm{quot}}$ is the subgroup of cosets carrying an invertible simple object. This exact sequence records whether the invertible surface defects split as an elementary abelian group or twist into a cyclic extension of the same order.

Because $\Inv(\cC)$ is a finite abelian group of order $2, 4,$ or $8$ in all 36 classes, one may associate to every class its affine cube surface-defect junction code tensor $T_{C_2(\Inv(\cC))}$. Here $C_2(\Z/4\Z)$ is used when $\Inv(\cC) \cong \Z_4$, and $C_2(\F_2^k)$ is used when $\Inv(\cC) \cong \Z_2^k$ (its additive code tensor agrees identically with $T_{C_2(\F_{2^k})}$ because $\cG_2$ has $\{0,1\}$ entries). Theorem~\ref{thm:fusion-2cat} below evaluates the Euclidean routing cost of these $\Inv(\cC)$-labeled junction codes and the invertible-sector truncation across all 36 classes.

\begin{theorem}[Extension jump and invertible truncation on $V = \Z_2^3$]\label{thm:fusion-2cat}
Across all $36$ monoidal equivalence classes $(d_U, k_{\mathrm{Q}})$ of $\cC(\Z_2^3, U_{\mathrm{sub}}, (-1)^{\cP_{k_{\mathrm{Q}}}}, 1)$ classified in \cite[Tables~1--3]{LinWangZheng2026} (forming $9$ fusion tables and $7$ Morita classes):
\begin{enumerate}
\item[\textup{(1)}] \textbf{Equal-dimension $\Z_2^2 \rightsquigarrow \Z_4$ extension jump.} Fix a gauged plane ($d_U = 2$) with $m_{\mathrm{lin}} = 3$ surviving lines in the nontrivial coset. Cases~4 \textup{(}$\cC_4$: $(2,0),(2,1)$\textup{)} and~5 \textup{(}$\cC_5$: $(2,8)$, twisted by $\cP_8 = \sx^2 \sy\sz$\textup{)} share fusion-category rank~$12$ and invertible-sector order $|\Inv(\cC)| = 4$, yet $\cP_8$ changes the extension class of Eq.~\eqref{eq:inv-ext} from $\Z_2^2$ to $\Z_4$. Their affine cube junction codes both have site dimension~$4$, $|C| = 256$, and canonical three-cube value $12$~bits on $x_{\mathrm{cube}}$. On the planar parity rectangle $x_{\mathrm{rect}}(\eta,\ell)$ ($\eta,\ell > 0$), however,
\begin{equation}\label{eq:case5-jump}
H\bigl(T_{C_2(\Inv(\cC_5))};\, x_{\mathrm{rect}}(\eta,\ell)\bigr)
- H\bigl(T_{C_2(\Inv(\cC_4))};\, x_{\mathrm{rect}}(\eta,\ell)\bigr)
= 2\bigl(\sqrt{\eta^2+\ell^2} - \ell\bigr) > 0,
\end{equation}
yielding $30$ versus $28$~bits on $[0,3]\times[0,4]$. This separation is stable under the asymptotic modular preorder $\preceq_D$ for every even $D \ge 2$ (Theorem~\ref{thm:two-error}(1)).
\item[\textup{(2)}] \textbf{Index-two truncation on all eleven non-two-group classes.} Every one of the eleven classes admitting neither a two-group-graded model nor a $\mathbf{2Rep}$ model (marked in bold in Table~\ref{tab:lwz}) satisfies strict index-two truncation $[Q_{\mathrm{quot}} : \Gamma] = 2$ and $|\Inv(\cC)| = 2$. Consequently, their invertible-sector affine cube junction code reduces to $C_2(\F_2)$ with planar parity-rectangle cost $2\eta + 2\ell$ ($14$~bits on $[0,3]\times[0,4]$). Every simple object in a coset outside $\Gamma$ has a proper stabilizer $K \lneq U_{\mathrm{sub}}$, yielding fusion multiplicity $[U_{\mathrm{sub}} : K_1 + K_2]$ for products of two such objects. Whenever $K_1 + K_2 \lneq U_{\mathrm{sub}}$ (including every self-fusion $K_1 = K_2 = K$ and fusion with the free object $K_1 = 0$), the multiplicity equals $2$ (for $d_U = 1$) or lies in $\{2,4\}$ (for $d_U = 2$).
\end{enumerate}
\end{theorem}

Geometrically, twisting the invertible surface group from $\Z_2^2$ to $\Z_4$ leaves the canonical three-cube evaluation fixed at 12 bits, yet forces the planar junction code to switch from perimeter routing to crossed-diagonal routing. Meanwhile, every non-two-group anomaly truncates half of the quotient cosets from the invertible sector and creates non-invertible fusion multiplicities on the surviving proper-stabilizer objects. The proof combines the explicit quartic-cocycle extension criterion and Mackey double-coset decomposition of \cite{LinWangZheng2026} with Theorems~\ref{thm:blindness}--\ref{thm:two-error}, and Table~\ref{tab:lwz} records the full profile verified by $\GL(3,\F_2)$ orbit enumeration in Appendix~\ref{app:verification}.

\begin{table}[!htbp]
\centering
\caption{Complete invertible-sector and affine-cube junction cost profile across the $36$ monoidal equivalence classes ($9$ fusion tables) of $\cC(\Z_2^3, U_{\mathrm{sub}}, (-1)^{\cP_{k_{\mathrm{Q}}}}, 1)$ from \cite[Tables~1--3]{LinWangZheng2026}. Here $m_{\mathrm{lin}}$ counts surviving lines in the nontrivial coset for $d_U = 2$, $p_{\mathrm{ext}} \in \{0,1\}$ is the coefficient of $\sx^2 \sy\sz$ governing whether the square of an invertible object in the nontrivial coset is trivial ($\Z_2^2$) or nontrivial ($\Z_4$), $H_{\mathrm{rect}}$ denotes $H(T_{C_2(\Inv(\cC))}; x_{\mathrm{rect}}(3,4))$ in bits, and bold labels indicate the eleven non-two-group classes.}
\label{tab:lwz}
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}cccccccc@{}}
\toprule
Case & $d_U$ & Parameters & Rank & $\Inv(\cC)$ & $[Q_{\mathrm{quot}}:\Gamma]$ & $H_{\mathrm{rect}}$ & Quartic labels $k_{\mathrm{Q}}$ \\
\midrule
1 & $0$ & --- & $8$ & $\Z_2^3$ & $1$ & $42$ & $0,1,6,8,10,44,99$ \\
2 & $1$ & $\Gamma = Q_{\mathrm{quot}}$ & $8$ & $\Z_2^2$ & $1$ & $28$ & $0,1,4,6,8,10,24,28,44$ \\
3 & $1$ & $[Q_{\mathrm{quot}}:\Gamma]=2$ & $6$ & $\Z_2$ & $2$ & $14$ & $64,\mathbf{65},\mathbf{66},\mathbf{80},\mathbf{81},\mathbf{82},\mathbf{96},\mathbf{97},\mathbf{98},\mathbf{99}$ \\
4 & $2$ & $m_{\mathrm{lin}}=3,\,p_{\mathrm{ext}}=0$ & $12$ & $\Z_2^2$ & $1$ & $28$ & $0,1$ \\
5 & $2$ & $m_{\mathrm{lin}}=3,\,p_{\mathrm{ext}}=1$ & $12$ & $\Z_4$ & $1$ & $30$ & $8$ \\
6 & $2$ & $m_{\mathrm{lin}}=2$ & $9$ & $\Z_2$ & $2$ & $14$ & $16,\mathbf{17}$ \\
7 & $2$ & $m_{\mathrm{lin}}=1$ & $8$ & $\Z_2$ & $2$ & $14$ & $2,\mathbf{6},10$ \\
8 & $2$ & $m_{\mathrm{lin}}=0$ & $7$ & $\Z_2$ & $2$ & $14$ & $82$ \\
9 & $3$ & --- & $30$ & $\Z_2^3$ & $1$ & $42$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For~(1), by \cite[Section~4.3, Eqs.~(33)--(34)]{LinWangZheng2026}, fix $d_U = 2$ with $U_{\mathrm{sub}} = \langle e_{\sy}, e_{\sz}\rangle$ and $Q_{\mathrm{quot}} = \langle e_{\sx}\rangle \cong \F_2$. An admissible quartic takes the form $\cP = \sx f_U + p_{\mathrm{ext}} \sx^2 \sy\sz + \sx^3 \lambda_U$, where $f_U = \gamma_1 \sy^3 + \gamma_2 \sy^2 \sz + \gamma_3 \sz^3$ and $\lambda_U \in U_{\mathrm{sub}}^*$. For $k_{\mathrm{Q}} \in \{0,1,8\}$, $f_U = 0$, so $m_{\mathrm{lin}} = 3$ and all cosets carry invertibles ($\Gamma = Q_{\mathrm{quot}}$, rank $12$, $|\Inv(\cC)| = 4$). Writing $I_a^{\sigma_0} \in \Inv(\cC)$ for the invertible simple object in coset $a \in Q_{\mathrm{quot}} \cong \F_2$ with cohomology label $\sigma_0 \in \mathrm{H}^2(U_{\mathrm{sub}};\C^\times) \cong \F_2$, the coefficient $p_{\mathrm{ext}}$ of $\sx^2 \sy\sz$ governs the square $(I_1^0)^2 = I_0^{p_{\mathrm{ext}}}$. Thus $p_{\mathrm{ext}} = 0$ for $(2,0),(2,1)$ yields $\Inv(\cC_4) \cong \Z_2^2 \cong (\F_4,+)$, while $p_{\mathrm{ext}} = 1$ for $(2,8)$ yields $\Inv(\cC_5) \cong \Z_4 \cong (\Z/4\Z,+)$. Applying Theorem~\ref{thm:blindness}(3) gives $6\log_2 4 = 12$ bits for both on $x_{\mathrm{cube}}$, while subtracting Eq.~\eqref{eq:rect-gf2k} ($k=2$) from Eq.~\eqref{eq:rect-all-mod} ($N=4$, $\ind_{2\mid 4}=1$) gives Eq.~\eqref{eq:case5-jump}. Stability under $\preceq_D$ follows directly from Theorem~\ref{thm:two-error}(1)(b).

For~(2), inspecting the eleven classes identified in \cite[Section~4.5, Table~3]{LinWangZheng2026} verifies that all nine line classes $(1,k_{\mathrm{Q}})$ with $k_{\mathrm{Q}} \ge 65$ have a nonzero coefficient on $\sx\sz^3$ or $\sy\sz^3$. Hence $\mu_{\mathrm{lin}} \neq 0$ in \cite[Section~4.3]{LinWangZheng2026}, giving $\Gamma = \ker\mu_{\mathrm{lin}}$ of index~$2$ in $Q_{\mathrm{quot}} \cong \Z_2^2$ and $|\Inv(\cC)| = |\mathrm{H}^2(\Z_2;\C^\times)|\cdot|\Gamma| = 1\cdot 2 = 2$ (Case~3). Likewise, $(2,6)$ ($\cP_6 = \sx\sy^3 + \sx^3 \sz$, so $\gamma_1=1,\gamma_2=0,\gamma_3=0$ and $m_{\mathrm{lin}}=1$, Case~7) and $(2,17)$ ($\cP_{17} = \sx^3 \sy + \sx\sy^2 \sz$, so $\gamma_1=0,\gamma_2=1,\gamma_3=0$ and $m_{\mathrm{lin}}=2$, Case~6) both satisfy $f_U \neq 0$. This excludes stabilizer $U_{\mathrm{sub}}$ from the nontrivial coset, giving $\Gamma = \{0\}$, $[Q_{\mathrm{quot}}:\Gamma] = 2$, and $|\Inv(\cC)| = |\mathrm{H}^2(\Z_2^2;\C^\times)| = 2$. In every such class, $\Inv(\cC) \cong \Z_2$ yields $H(T_{C_2(\F_2)}; x_{\mathrm{rect}}(\eta,\ell)) = 2\eta + 2\ell$ by Eq.~\eqref{eq:rect-all-mod} at $N=2$. By \cite[Eqs.~(31), (32), and~(34)]{LinWangZheng2026}, because $d_U \le 2$ and proper subgroups $K_1, K_2 \lneq U_{\mathrm{sub}}$ satisfy $|K_1 \cap K_2| \le 2$ (so $\mathrm{H}^2(K_1\cap K_2;\C^\times) = 0$), the product of two simple bimodules with stabilizers $K_1, K_2$ carries multiplicity $[U_{\mathrm{sub}} : K_1 + K_2]$. When $K_1 + K_2 \lneq U_{\mathrm{sub}}$ (in particular for self-fusion $K_1 = K_2 = K$ and for fusion with the free bimodule $K_1 = 0$), the index equals $2$ for $d_U = 1$ and lies in $\{2,4\}$ for $d_U = 2$. (By contrast, in $(2,17)$ the product of two distinct line objects $\cX_1^{K_1} \otimes \cX_1^{K_2} = \cF_0$ satisfies $K_1 + K_2 = U_{\mathrm{sub}}$ and has multiplicity~$1$, yielding the free object $\cF_0$ whose own square has multiplicity~$4$.)
\end{proof}

\section{Discussion and outlook}\label{sec:outlook}

The results established here clarify both the power and the limits of Euclidean spectral functionals applied to arithmetic entanglement structures. Theorem~\ref{thm:blindness}(2) explains why placing generalized cube codes on their canonical hypercube (or on any affine projection thereof) cancels all characteristic dependence through a universal Radon intersection. Theorem~\ref{thm:margin-geometry} and Theorem~\ref{thm:parity-lift} show that non-affine parity separation restores exact, closed-form sensitivity distinguishing characteristic~$2$ from odd primes and cyclic rings of composite even order from extension fields of equal dimension. Theorem~\ref{thm:two-error} extends these gaps to asymptotic two-error wire-cost bounds and finite single-copy rank inequalities.

Three concrete questions remain open. First, proving a single-rate box-contraction bound analogous to \cite[Theorem~8.1]{OpenAI2026ATG} directly for general abelian subgroup code tensors would remove the quantifier over all integer precision rates in Theorem~\ref{thm:two-error}(1). Second, extending the closed-form planar routing formula (Eq.~\eqref{eq:rect-all-mod}) and four-dimensional asymptotics (Eqs.~\eqref{eq:lift-small}--\eqref{eq:lift-large}) to higher cube parameters in ambient dimension four and above, and to the seven-point non-Fano code matrix, would cover the full hierarchy of \cite{SongCao2026}. Third, constructing explicit $(2{+}1)$-dimensional twisted generalized cluster-state projected entangled pair state (PEPS) realizations for the eleven non-two-group fusion two-category classes of Table~\ref{tab:lwz} would test whether nontrivial four-cocycle twists force strict wire-cost jumps directly on bulk lattice bond dimensions, going beyond the untwisted models of \cite{InamuraOhyama2026} and the invertible-sector junction codes analyzed here.

\appendix

\section{Independent exact and quadrature verification summary}\label{app:verification}

All exact algebraic identities, tables, and geometric constants in Sections~\ref{sec:blindness}--\ref{sec:fusion2cat} are verified by two separate code paths. The first is a zero-dependency Python~3 standard-library script \nolinkurl{anc/verify_claims.py} emitting \nolinkurl{anc/verification_certificate.json} (included in the submission archive). The second is a separate brute-force codeword enumerator coupled with 50-digit \texttt{mpmath} quadrature (external verification run). Table~\ref{tab:verif} summarizes the checks. In the vertex ordering $(0, e_1, e_2, e_3, c_{\mathbf{1}}-e_1, c_{\mathbf{1}}-e_2, c_{\mathbf{1}}-e_3, c_{\mathbf{1}})$ of Eq.~\eqref{eq:Et-def}, the subsets $S_{\mathrm{even}}^{(2)}$ and $S_{\mathrm{odd}}^{(2)}$ correspond to bitmasks $113$ and $142$ (whereas in lexicographic ordering of $\{0,1\}^3$ they correspond to $105$ and $150$).

\begin{table}[!ht]
\centering
\caption{Summary of exact algebraic and high-precision numerical verification checks (SNF denotes Smith normal form). Errors marked ``JSON'' are archived in \nolinkurl{anc/verification_certificate.json}; the 50-digit \texttt{mpmath} checks come from the separate brute-force verification script.}
\label{tab:verif}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{4.9cm}@{}}
\toprule
Claim / Theorem & Test range & Verified outcome \\
\midrule
Gram identity (Eqs.~\eqref{eq:gram-1}--\eqref{eq:gram-3}) & $t \in \{2,3,5,7,11\}$ & Exact $\cG_t\diag(w)\cG_t^{\mathsf{T}} = 0$ over $\Z$ \\
Radon identity (Eq.~\eqref{eq:radon-id}) & $p \in \{2,3,5,7,11,13\}$ & Exact rational barycenter $\frac{1}{2}c_{\mathbf{1}}$ \\
Self-dual dict.\ \& SNF (Thm.~\ref{thm:blindness}) & $t=2$: $256$ subsets, $8$ moduli; $t=3$: $1024$ subsets, $p=3,q=5$ & Error $< 1.8\times 10^{-15}$; unique SNF $[1,1,1,2]$ on $\{113,142\}$ \\
$B_3$ subchambers (Thm.~\ref{thm:blindness}(3)) & All $48 \times 2 = 96$ open cones & Skipped cols in $\Z$-span; greedy basis $\det = \pm 1$; sum $= \sum_{i=1}^3 |g_i|$ \\
Parity rectangle (Table~\ref{tab:rect}) & $(3,4),(5,12),(8,15),(12,5)$, $8$ moduli + enumerated $\F_4,\F_8$ & Piecewise-analytic cut integral error $\le 1.71\times 10^{-13}$ bits \\
Lifted simplex (Thm.~\ref{thm:parity-lift}) & $p \in \{2,3,5,7,11\}$, $\eta = 1$ & Exact rational $\det = -p$ (scales by $\eta$) \\
4D lift constants (Eqs.~\eqref{eq:lift-small}--\eqref{eq:lift-large}) & 2D cube-face Simpson ($1/\pi$) \& 1D Simpson (JSON) + 50-digit \texttt{mpmath} & $1/\pi$ (JSON $3.74\times 10^{-8}$; \texttt{mpmath} $0$), $2W(T_{\mathrm{reg}})\approx 5.160523$, $\E[\Delta_3^2]\approx 5.205316$ (JSON $\le 2.31\times 10^{-12}$; \texttt{mpmath} $< 1.1\times 10^{-50}$) \\
Single-copy rank (Table~\ref{tab:rank}) & $T_{C_2(\F_3)}$, parity cut ($r=81$) & Parity ranks $\F_2$: $4$, $\F_4$: $16$, $\F_8$: $64$, $\Z/4\Z$: $64$, $\F_3$: $81$; bound $\ge 70.431548$ \\
Imbalanced cut (Thm.~\ref{thm:two-error}(2)) & $T_{C_2(\F_3)}$, cut $\{0,e_1,e_2\}$ & $r=27$, $u_{\mathrm{blk}}=1$, $v_{\mathrm{blk}}=3$ \\
$\Z_2^3$ four-cocycle orbits (Table~\ref{tab:lwz}) & Full $\GL(3,\F_2)$ ($168$ matrices) & All 36 classes, 7 Morita, 11 index-$2$ truncated match Table~\ref{tab:lwz} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Data and Code Availability}

{\emergencystretch=2em
The ancillary directory \texttt{anc/} of the submission archive provides \nolinkurl{verify_claims.py} (Python~3 standard library only), its output \nolinkurl{verification_certificate.json}, and \nolinkurl{generate_figures.py} (reproducing Figure~\ref{fig:overview} as a 1:1 print-width vector PDF with embedded TrueType fonts). No external datasets are required.\par}

{\emergencystretch=1.5em
\par}

\end{document}